\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=28mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{153D50}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Unforced non-self-dual central zeros in a CM division tower: explicit points and the Birch--Swinnerton-Dyer formula},pdfauthor={Jannik Wappler}}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}
\newcommand{\C}{\mathbf C}
\newcommand{\OO}{\mathcal O}

\newcommand{\Sh}{\mathrm{Sha}}
\newcommand{\Sel}{\mathrm{Sel}}
\newcommand{\Reg}{\mathrm{Reg}}
\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\Nm}{\mathrm N}
\newcommand{\eps}{\varepsilon}
\newcommand{\vp}{\varpi}
\newcommand{\tw}{E'_+}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink} Unforced non-self-dual central zeros\\[3pt]
in a CM division tower:\par}
\smallskip
{\large explicit points and the Birch--Swinnerton-Dyer formula\par}
\medskip
{\large Jannik Wappler\par}{\small Version 4\par}
\medskip
\begin{minipage}{0.94\linewidth}\small\itshape
OpenAI Codex and Anthropic Claude Code assisted substantially with the exploration, proofs, computations and writing under the author's direction. Independent AI audits checked the zeros, points, index, Selmer arguments and primary-part computations. Separate AI reviews examined the conditional rank argument and the derivative calculation. A human expert has yet to review the work.
\end{minipage}
\end{center}
\begin{abstract}
Eight characters of order twelve at the first level of a split CM division tower give simple central zeros. The functional equations pair distinct series. We prove exact vanishing by bounding every conjugate of an integral sum of division values. Two quartic twists over a sextic field supply nonzero point projections for all eight characters. For each twist the Galois and CM translates of one point form a basis modulo torsion. The 2- and 3-primary parts of the Tate--Shafarevich groups vanish. The 5-primary parts have orders one and 25, the latter inherited from the quadratic base field. Using elliptic units and a paired test on dual characters, we prove unconditionally that both groups have trivial $p$-primary part at every prime $7\le p\le20\,000$. The orders supported on primes through $20\,000$ thus agree with the numerical BSD quotients to about 100 digits. Accepting the December 2026 OpenAI finiteness preprint gives finite groups and a second determination of the ranks without a point search, using power residues at 7 and 151. We explain why a complex derivative formula alone does not give the corresponding family statement. The exact orders and full BSD formula over the sextic field remain open.
\end{abstract}

\section{The example and its scope}
Put $K=\Q(i)$, $\OO=\Z[i]$, $\vp=6+5i$, and let $E_{34}$ be
$y^2=x^3-34^2x$. We use $[i](x,y)=(-x,iy)$ and arithmetic Frobenius.
The prime $61=\vp\bar\vp$ is split. Let $\psi$ be the Hecke character of $E_{34}/K$ of type $(1,0)$. For $\alpha=x+iy$ define
\[
 \chi_{A,B}(\alpha)=\zeta_{60}^{A d(x+11y)+B d(x-11y)},\qquad
 2^{d(a)}=a\pmod {61},\quad \zeta_m=e^{2\pi i/m}.
\]
Here $2$ has order 60 and $2^{15}=11$ modulo 61. The coordinates correspond to $\vp,\bar\vp$ respectively. Extend by zero off the units. We write $\chi'=\chi_{A,B}\circ\psi$ on ideals away from the bad primes, or for the resulting character of the action on $E_{34}[61]$. Throughout, $\rho_{A,B}=\bar\psi\chi'$ denotes the primitive Hecke character with all its own Euler factors.

\begin{theorem}\label{main}
Each of the eight series $L(\rho_{A,B},s)$ in Table~\ref{zeros} has a simple zero at $1$, differs from its norm-adjusted dual and has non-real root number. All eight division characters have nonzero point projections.

Let $\theta^3-\theta^2-20\theta+9=0$, $M=K(\theta)$, $D=i\vp^3$ and $D'=-i\,61^2\vp$. Write $E'_+$ and $E'_-$ for $y^2=x^3-dx$ with $d=D,D'$ respectively. In table order the two blocks give the nontrivial cubic factors for these two twists. For either twist $E$, with its respective point $P$ in \eqref{point} or \eqref{minuspoint} and $\sigma$ a generator of $\Gal(M/K)$,
\[
 E(M)=\langle(0,0)\rangle\oplus\OO P\oplus\OO\sigma P,\qquad
 \operatorname{ord}_{s=1}L(E/M,s)=4 .
\]
Over $M$ both 2- and 3-primary parts of $\Sh$ vanish. The 5-primary part vanishes for $\tw$ and is $(\Z/5\Z)^2$ for $E'_-$, entirely by restriction from $K$. For every prime $7\le p\le20\,000$,
\[
 \Sh(E'_+/M)[p^\infty]=\Sh(E'_-/M)[p^\infty]=0 .
\]
Thus $\Sh_{\le20\,000}:=\bigoplus_{p\le20\,000}\Sh(E/M)[p^\infty]$
has order one on the plus twist and 25 on the minus twist, unconditionally.

\emph{Conditional addition.} Accepting \cite{ShaAV}, both full groups are finite and their orders are respectively $u_+$ and $25u_-$ with all prime factors of $u_\pm$ greater than $20\,000$. Under the same input Section~\ref{nosearch} recovers rank four on each twist without using the displayed generators.
\end{theorem}

\begin{center}
\small
\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}lcccccccc@{}}
\toprule
Twist & $\#\Sh_K$ & Rank & Index & $2,3$ parts & $5$ part & $7\le p\le20\,000$ & $\#\Sh_{\le20\,000}$ & BSD quotient\\
\midrule
$\tw$ & 9 & 4 & 1 & 0 & 0 & 0 & 1 & $\approx 1$\\
$E'_-$ & 225 & 4 & 1 & 0 & $(\Z/5\Z)^2$ & 0 & 25 & $\approx 25$\\
\bottomrule
\end{tabular}\par
\smallskip
\emph{After the base order, all columns refer to $M$. Only the last is numerical.}
\end{center}

\paragraph{Context.}
Computational tests of BSD have a long history. Grigorov, Jorza, Patrikis, Stein and Tarni\c{t}\u{a}-P\u{a}tra\c{s}cu \cite{G} combine computation and theorems for individual elliptic curves. Keller and Stoll \cite{KS} give exact verifications for modular abelian surfaces. Van Bommel \cite{VB} studies numerical verification up to squares for higher-genus Jacobians.
Best et al.\ \cite[\S9.4]{Best} document non-self-dual analytic rank-one examples in the LMFDB. The occurrence of such zeros is already known.

Li, Liu and Tian \cite{LLT} treat parts of BSD in analytic rank one for CM elliptic curves over $\Q$. Burungale, Castella, Skinner and Tian \cite{BCST} obtain rational points from a Selmer corank-one hypothesis in the good ordinary CM setting. These self-dual settings differ from the individual factors here. We use the nonzero-value result of Burungale--Flach \cite{BF} over $K$ and their determinant theorem in Section~\ref{range}. The specialization identity there follows from existing theory. Our contribution here is the effective paired criterion, the analysis of its exceptions at 349 and 1237 and the verified range. We make no priority claim.

\section{Eight exact simple zeros}
Write $\psi((\alpha))=\eps(\alpha)\alpha$. The primary associate convention for $y^2=x^3-x$ gives the unit multiplier making the generator $1$ modulo $(1+i)^3$, multiplied here by the quadratic twist character of discriminant $136$ on the norm. Since $\chi(i)=i^{A-B}$, the generator formula for $\rho$ is $\bar\alpha\,\xi(\alpha)$, with $\xi=\chi\eps^{A-B-1}$. In the first block $\chi(i)=i$ and $\xi=\chi$. In the second $\chi(i)=-i$ and squaring the primary multiplier leaves the character $(-1)^y$ on elements of odd norm, extended by zero otherwise. The quadratic twist disappears. Both exponents at 61 are nonzero. Thus the primitive conductor is $(F)$ with $F=61$ or $122$, respectively.

\begin{table}[ht]
\centering\small
\caption{Primitive root multipliers and uncompleted derivatives, rounded. The third column is the label of the dual series.}\label{zeros}
\begin{tabular}{@{}rcccc@{}}
\toprule
$F$&$(A,B)$&$(-B,-A)$&$W$&$L'(\rho,1)$\\\midrule
61&$(5,20)$&$(40,55)$&$0.60668-0.79495i$&$2.16339+4.37247i$\\
61&$(25,40)$&$(20,35)$&$-0.99908-0.04285i$&$2.18175+0.04676i$\\
61&$(20,35)$&$(25,40)$&$-0.99908+0.04285i$&$2.18175-0.04676i$\\
61&$(40,55)$&$(5,20)$&$0.60668+0.79495i$&$2.16339-4.37247i$\\\midrule
122&$(25,10)$&$(50,35)$&$-0.99429-0.10672i$&$6.35198+0.33991i$\\
122&$(5,50)$&$(10,55)$&$-0.55454+0.83215i$&$2.76539-1.48032i$\\
122&$(10,55)$&$(5,50)$&$-0.55454-0.83215i$&$2.76539+1.48032i$\\
122&$(50,35)$&$(25,10)$&$-0.99429+0.10672i$&$6.35198-0.33991i$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Duality and a rigorous enclosure}
Write $L(s)=\sum a_n n^{-s}$. Conjugating ideals identifies the dual series with the label $(-B,-A)$. Already
\[
 a_5=(2-i)\xi(2+i)+(2+i)\xi(2-i),\qquad \bar a_5=a_5/\chi(5).
\]
The ratio $(2+i)/(2-i)$ is not a root of unity, so $a_5\ne0$. Since $d(5)=22$ and $22(A+B)\equiv\pm10\bmod60$, the coefficient is non-real. This excludes both self-duality up to the norm twist and accidental equality of the two series.

Put $h=\pi/F$, $\Theta(t)=\sum a_n e^{-hnt}$ and
$\Lambda(s)=h^{-s}\Gamma(s)L(s)$. Poisson summation on each residue class gives
\[
 W=-\frac{i}{F}\sum_{a\bmod F\OO}\xi(a)e^{2\pi i\Re(a)/F},
 \quad\Theta(t)=Wt^{-2}\overline{\Theta(1/t)},\quad
 \Lambda(s)=W\overline{\Lambda(2-\bar s)} .
\]
Indeed the Fourier transform with negative exponential of $\bar z e^{-ht|z|^2}$ is $-i(F/t)^2\bar w e^{-\pi F|w|^2/t}$. The finite transform at frequency $\beta$ contributes $\overline{\xi(\bar\beta)}$ times the sum at 1, vanishing on nonunits by primitivity. Conjugate the summation index to obtain the identity. Applying it twice gives $|W|=1$. The cyclotomic automorphism fixing $\mu_{12}$ and squaring $\mu_{61}$ multiplies $W$ by $\chi(2)^{-1}$, by reindexing with a scalar that is 2 modulo 61 and 1 modulo 12. This multiplier has order 12. Thus $W\ne\pm1$. The central functional equation only restricts the phase.

Splitting the Mellin integral at 1 and differentiating gives
\begin{align*}
 U&=\sum_{n\ge1}a_n e^{-hn}/n,& J&=\sum_{n\ge1}a_n E_1(hn)/n,\\
 L(1)&=U+W\bar U,& L'(1)&=J-W\bar J+(\log h+\gamma)L(1),
\end{align*}
where $E_1(x)=\int_x^\infty e^{-t}\,dt/t$ and $\gamma$ is Euler's constant.
Enumerate $\alpha=x+iy$ with $x>0,y\ge0$, adding $\bar\alpha\xi(\alpha)$ at $n=|\alpha|^2$. The divisor bound gives $|a_n|\le2n$. At $N=91F$ either reflected pair of tails is at most
$4e^{-h(N+1)}/(1-e^{-h})<10^{-119}$ since $E_1(x)\le e^{-x}/x$. Adding the error before the gamma correction, 416-bit complex balls give
\begin{equation}\label{balls}
 |L(1)|<10^{-95},\qquad |L'(1)|>2
\end{equation}
in each row. A separate computation used Euler factors, the theta quotient for $W$ and a split at $5/4$.

\subsection{Why the central values are exactly zero}
Use the lattice $\Omega\OO$ for $E_{34}$ with differential $dx/(2y)$, and let $Q$ correspond to $\Omega/61$. Define
\[
 G_+=-\frac{3x^2-1156}{2y},\qquad G_-=\frac{68x}{y},\qquad
 b_\chi=122\sum_{a\in(\OO/61)^\times}\chi(a)G_\pm([a]Q),
\]
using the sign of $\chi(i)=\pm i$. We claim
\begin{equation}\label{EK}
 \frac{b_\chi}{122}=\frac{61L(1)}{\Omega}
 \begin{cases}
 4(2-\chi(2)^{-1})&(+),\\
 8\chi(2)^{-1}&(-).
 \end{cases}
\end{equation}

For details let $Z(z)$ be the continuation to $u=0$ of
$\sum_{\lambda\in\Omega\OO}(z+\lambda)^{-1}|z+\lambda|^{-2u}$.
It is periodic and odd and differs from Weierstrass zeta by a real-linear term, so $Z(P+R)-Z(P)-Z(R)$ is the chord slope, with the tangent convention \cite{CK}. Put $g=1,2$ respectively and $\xi=\chi\eta$ with $\eta$ the factor modulo $g$. Expand $4L(1+u)$ over generators, initially for $\Re u>1/2$. Group them as $\alpha=ga+61b+61g\lambda$ with $\lambda\in\OO$. Since $\eta(61)=1$, continuation gives
\[
 \frac{4\cdot61g}{\chi(g)}\frac{L(1)}{\Omega}
 =\sum_a\chi(a)\sum_{b\bmod g}^{*}\eta(b) Z([a]Q+b\Omega/g).
\]
For $g=1$ the inner term is $Z([a]Q)$. Now $2Z(P)-Z(2P)=G_+(P)$ and reindexing gives the first line. For $g=2$ the shifts are the half-periods of $(34,0),(-34,0)$ with opposite weights. Their $Z$-values vanish, and the difference of slopes is $y/(x-34)-y/(x+34)=G_-$. This proves \eqref{EK}.

For any finite valuation $v$ and any nonzero 122-torsion point $R$, we have $v(x(R))\ge-2v(122)$. Indeed if $v(x)<0$, the integral formal parameter $t=-x/y$ has valuation $-v(x)/2>0$. In $[122]t=122t+O(t^2)=0$ the higher coefficients are integral, giving $v(t)\le v(122)$. Each slope above has square equal to the sum of three abscissae, with multiplicity, of nonzero points killed by 122. Thus $b_\chi$ is integral.

Every embedding fixing $K$ sends $Q$ to $[d]Q$ for a unit label $d$ and acts on $\mu_{12}$ by $u=1$ or 5. Reindexing sends $b_\chi$ to $\chi^u(d)^{-1}b_{\chi^u}$. The labels are closed under multiplication by 5. Other embeddings follow by complex conjugation. Since
$\Omega=\int_{34}^\infty dx/\sqrt{x^3-1156x}>2/\sqrt{34}>1/3$,
\eqref{balls} and \eqref{EK} bound every conjugate by $122\cdot12\cdot61\cdot3\cdot10^{-95}<1$. The integral norm must vanish. Both multipliers in \eqref{EK} are nonzero, proving exact vanishing and, with \eqref{balls}, simplicity.

\section{The field and the point}
In Sections~3--6 we concentrate on $(5,20)$ and $(25,40)$. Their coefficient conjugates under $\zeta_{12}\mapsto\zeta_{12}^5$ exchange the labels. The other two series in the block come from duality. In particular these four zeros are related.

The polynomial of $\theta$ has discriminant $9\cdot61^2$. The element $(\theta^2+\theta)/3$ satisfies $X^3-14X^2+45X-9=0$, so $1,\theta,(\theta^2+\theta)/3$ give the maximal basis of the cyclic cubic of conductor 61 (discriminant $61^2$, with discriminant one impossible). Coprime discriminants give this same basis over $\OO$ for $\OO_M$, and $d_M=-2^6 61^4$.
Set $\omega((\alpha))=\zeta_3^{d(\Nm\alpha)}$. The fourth powers of the two characters $\chi'$ are $\omega,\omega^2$, since the two residue coordinates multiply to the norm. These cut out $M/K$ by the cubic subfield description of the conductor-61 field.

\subsection{The quartic factor}
Let $\delta=D/1156$, $\nu^4=\delta$ and $\kappa(g)=g\nu/\nu$. The map
\[
 j:\tw\longrightarrow E_{34},\qquad (x,y)\longmapsto(\nu^{-2}x,\nu^{-3}y)
\]
satisfies $g(j)=[\kappa(g)]j$. The CM character of $\tw$ is therefore $\psi\kappa^{-1}$. To check its orientation, $D=-415-234i$ and the substitution
\[
 x=(1+i)^2X-1,\qquad y=(1+i)^3Y-(1+i)^2X-1+i
\]
gives coefficients $(-1+i,2i,1,-104-59i,29-52i)$ and discriminant $D^3$. At $\vp$ the type is III$^*$ by Tate's algorithm. Thus the conductor of the curve over $K$ is $(\vp)^2$, and the conjugate CM character $\rho_0$ has conductor $(\vp)$. Its values on generators are $\bar\alpha$ times a Gaussian unit. The unique character modulo $\vp$ with values in $\mu_4$ taking $i$ to $i$ is $\chi_{45,0}$, since $d(11)=15$. Hence
\[
 \rho_0((\alpha))=\bar\alpha\chi_{45,0}(\alpha),\qquad
 \rho_0/\bar\psi=\kappa=(\chi')^9 .
\]
The last equality follows also by evaluating $\chi_{45,0}$ on $\eps(\alpha)\alpha$. The quartic field is of degree four by the valuation of $\delta$ at $\vp$. Consequently the fixed field of $\ker\chi'$ is
$F_\chi=M(\nu)$ of degree twelve over $K$. For the dual labels take the conjugate field. We have
\[
 \rho_{5,20}=\rho_0\omega,\quad \rho_{25,40}=\rho_0\omega^2,\qquad
 L(\tw/M,s)=\prod_{j=0}^2 L(\rho_0\omega^j,s)L(\bar\rho_0\omega^j,s)
\]
by Artin formalism with primitive factors.

Under $j$, the $M$-points are exactly the points satisfying $hQ=[\kappa(h)]Q$ for $h\in\Gal(F_\chi/M)$. After tensoring over $\OO$ with $\C$ via $i\mapsto i$, the remaining action is the cubic action twisted by $\kappa$. Its two nontrivial cubic lines therefore have characters $\kappa\omega,\kappa\omega^2$ once the rank calculation below is made. The other CM embedding supplies the conjugates. Reindexing ideals by conjugation gives the dual labels in Table~\ref{zeros}. This distinction between conjugating values and conjugating ideals matters for the field of definition.

\subsection{An explicit rank-four lattice}
Take $\sigma\theta=(\theta^2-2\theta-12)/3$, $T=(0,0)$ and $P=(x,y)$ with
\begin{equation}\label{point}
\begin{aligned}
9x&=365-438i+(250-300i)\theta+(-70+84i)\theta^2,\\
27y&=13491-16055i+(-19890-5656i)\theta+(3582+1948i)\theta^2 .
\end{aligned}
\end{equation}
Substitution modulo the cubic gives $y^2=x^3-Dx$. The reductions above 37 with $i=6,31$ and $\theta=11$ have orders 26 and 36 respectively, by counting squares. Torsion injects in each unramified reduction since $1<37-1$. Thus the torsion is precisely $\langle T\rangle$, and $P$ has infinite order.

In these coordinates $\Tr P=T$. Indeed $P+T=(-D/x,Dy/x^2)$ and its distinct conjugates lie on
$Y=(-5+6i)X+(702-1245i)/61$ by substitution. Hence $\Tr(P+T)=O$. In the rational Mordell--Weil group the span generated by $P$ under $\OO[\sigma]$ is a nonzero cyclic module over the field $K[X]/(X^2+X+1)$, giving rank at least four.

\subsection{The descent at 2}
Let $\lambda=1+i$. The isogeny with kernel $\langle T\rangle$ has target $y^2=x^3+4Dx$, isomorphic to $\tw$ since $\lambda^4=-4$. The dual differs by a unit after identification. The Kummer map to square classes is $x$ off $O,T$, with values $1,-D$ there. This follows from the divisor $2(T)-2(O)$ of $x$ and the usual degree-two isogeny descent.

Outside the primes above $2,\vp$ the valuations are even. PARI/GP's \texttt{bnfinit} followed by \texttt{bnfcertify} on $a=i\theta$, with polynomial $a^6+41a^4+418a^2+81$, gives class group $C_3$ and certifies the class and unit data. Here is a separate check of the parts needed. In the real cubic the Minkowski bound is $6\cdot61/27$. Among primes up to 13 only 3 and 11 split, and elements $-2+4\theta+(\theta^2+\theta)/3$ and $-5-\theta+(\theta^2+\theta)/3$ have absolute norms 3 and 11. The remaining small primes are inert, so the class number is one. The units
\[
 e_1=-4+9\theta,\qquad e_2=-2+4\theta+\theta^2
\]
have norms $-1,1$. In increasing root order their negative-sign vectors are $100,110$, and $-1$ gives $111$. In the quadratic extension by $i$ the three real places and one dyadic place ramify. Norms are totally positive, so the unit norm index in the ambiguous class formula is eight. The fixed class group thus has order $2^3/8=1$, ruling out 2-torsion.

The square classes unramified in valuation outside these two finite primes have basis
$i,e_1,e_2,1+i,\vp$. Indeed the first three span the units modulo squares by Dirichlet and the signs (a real square in $M$ is a square or a negative square in the real field, and $i$ is not a square). More explicitly, $i$ times a real unit cannot be a square since $(a+bi)^2$ purely imaginary forces $a=\pm b$ and gives imaginary part $\pm2a^2$ of odd dyadic valuation in the real cubic. The remaining two generators have independent odd valuations.
At the dyadic prime $D$ is a unit, so $x$ has even valuation by the equation, eliminating $1+i$. At the prime over $\vp$, $v(D)=9$. The local image has order two since the isogeny has kernel of size two and unit differential there (use the formal subgroup and the finite quotient). It is generated by $-D$, of odd valuation. The unit $i$ is nonsquare modulo 61. This imposes another independent condition. Thus $\dim_{\F_2}\Sel_\lambda\le3$.

If the rank is $2r$, the free part has $\OO$-rank $r$, and $\tw(M)/\lambda$ has dimension $r+1$ since $T$ has no $\lambda$-preimage. The rank lower bound forces $r=2$, $\dim\Sel_\lambda=3$ and $\Sh[\lambda]=0$. As 2 is associated to $\lambda^2$, the whole 2-primary part vanishes and $\dim\Sel_2=5$. The four independent points exhaust the rational space, so the rank over $K$ is zero.

\section{The full lattice}
Let $h$ be six times the absolute logarithmic projective height. We use the log-$x$ normalization
\[
 H(R)=\lim_{k\to\infty}4^{-k}h(x(2^kR)),\qquad
 \langle R,S\rangle=\tfrac12\big(H(R+S)-H(R)-H(S)\big).
\]
Write $\mathcal L$ for the lattice generated by $P,\sigma P,iP,i\sigma P$ modulo torsion.

\subsection{A uniform lower bound}
At $\mathfrak q=(2-i)$ the cubic is irreducible modulo 5 and $\sigma$ acts by fifth powering, as substitution shows. Here $D\equiv2$. On the special fibre Frobenius is $[-2+i]$. Indeed the count over $\F_5$ gives trace $-4$, so the possibilities are $-2\pm i$ by the Frobenius polynomial, and the differential singles out $-2+i$. Alternatively the ordinary group law verifies the identity on all 130 points over $\F_{125}$, more than the degree bound 20 for a nonzero difference.

For non-torsion $R$ put $W=(-2+i)R-\sigma R$. The two terms have height norms in ratio $\sqrt5$, so $W$ is non-torsion. The trace relation gives $\langle R,\sigma R\rangle=-H(R)/2$. Projecting $\sigma R$ perpendicular to $R$ and using $iR\perp R$ gives
\[
 H(W)=4H(R)-2\langle iR,\sigma R\rangle\le(4+\sqrt3)H(R).
\]
Since $W$ reduces to infinity above $\mathfrak q$, $v(x(W))\le-2$. At the prime over $\vp$, divide $x,y$ by the fourth and sixth powers of a local uniformizer. The new coefficient has valuation one and reduction type III. Both $i$ and $\sigma$ act trivially on the component quotient of order two, so $W$ lies in its kernel. Thus $v(x(W))\le4$ in the original coordinates. With $u=x/\sqrt D$ we get
\[
 h(u(W))\ge 2\log125+\tfrac12\log61.
\]
We extend the valuations fractionally when adjoining $\sqrt D$.

For completeness the height comparison uses the homogeneous duplication map
\[
 \Phi(U,V)=((U^2+V^2)^2,4UV(U^2-V^2)).
\]
In the sup norm, the ratio $\|\Phi(X)\|/\|X\|^4$ lies between $|8|_v$ and 1 at finite places. Normalize to $(u,1)$, $|u|\le1$, using inversion. Either $|u^2+1|\ge|2|$ or $|u|=1$ and $|u^2-1|=|2|$. At infinity the ratio is at most 8. For the lower bound the following finite interval test allows a different block length at each step.
\begin{enumerate}
\item Begin with $[0,1]^2$ for the real and imaginary parts of $u$. Inversion, signs and conjugation preserve the normalized iterate norms. Discard boxes with certified $|u|>1$.
\item Accept a box if for some $k=1,2,3$ the lower bound for
$\|\Phi^k(u,1)\|$ exceeds $0.97^{(4^k-1)/3}$. Otherwise bisect both coordinates and repeat.
\end{enumerate}
Outward ball arithmetic at 180 bits terminates with 198 accepted boxes. Restart at the normalized output of each block. By homogeneity, after blocks of total length $m$ the accumulated archimedean log correction divided by $4^m$ is at least $(1-4^{-m})\log(0.97)/3$. This subsequence gives the same limit since the one-step correction is bounded. Sum with complex weights two and the geometric series of finite-place weights $\sum_{j\ge1}4^{-j}=1/3$. The scaled coordinate has the same limit since $|h(u)-h(x)|\le(9/2)\log61$. We obtain
\[
 h(u)-A\le H\le h(u)+2\log8,\qquad A=6\log2-2\log(0.97).
\]
Consequently every non-torsion point satisfies
\[
 H(R)\ge B=\frac{6\log5+\frac12\log61-A}{4+\sqrt3}
 =1.3070824317\ldots .
\]

\subsection{Determinant and saturation}
Set $h_1=H(P)$ and $e=H(P+i\sigma P)/2-h_1$. The Gram matrix has two identical diagonal blocks with diagonal $h_1$ and off-diagonal $-h_1/2$. Its upper right block is skew with upper entry $e$. Thus
\[
 \sqrt{\det G}=3h_1^2/4-e^2.
\]
To enclose this without floating-point assumptions, iterate the map
$((U^2+DV^2)^2,4UV(U^2-DV^2))$ six times on integral projective coordinates of each abscissa. Use the three complex embeddings twice and subtract the log of the content of $\Nm_{M/\Q}(U+tV)$, interpolated at $0,\ldots,6$. This content equals the norm of $(U,V)$ by the multiplicativity of the Gauss norm on the conjugate linear factors at each prime. Divide by $4^6$ and allow error $24/4^6$ by the comparison just proved. This gives $0<\sqrt{\det G}<51$ and, using the unrounded intervals, $2\sqrt{\det G}/B^2<59.56$.

For index $n$ the full Gram determinant is $\det G/n^2$. The Hermite constant $\gamma_4=\sqrt2$ gives $B\le\sqrt2(\det G/n^2)^{1/4}$, hence $n\le59$. If $p\mid n$ but $p^2\nmid n$, the order-$p$ subgroup of the quotient admits scalar actions satisfying $i^2=-1$ and $\sigma^2+\sigma+1=0$. Both polynomials must have roots modulo $p$, requiring $p\equiv1\bmod12$. Including primes with $p^2\le59$ leaves Table~\ref{sat}.

\begin{table}[ht]
\centering\small
\caption{Saturation by reduction. Each listed set of rational primes suffices using all degree-one places above them.}\label{sat}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$p$&2&3&5&7&13&37\\\midrule
Initial classes&30&40&156&400&2380&52060\\
Primes $q$&37&37&53,89&1009&37,233,241&277,601\\
Survivors&0&0&0&0&0&0\\\bottomrule
\end{tabular}
\end{table}
If $p\mid n$, lifting an order-$p$ class and multiplying by $p$ gives a nonzero element of $\mathcal L/p\mathcal L$ divisible by $p$ in the full free quotient. Normalize its first nonzero coordinate to one. Include both translates by $T$ at 2, since odd $p$ absorb torsion. For each root of $i^2+1$ and of the cubic in $\F_q$, enumerate the points of the reduced curve, form their $p$-multiples, and retain only combinations belonging to that set. All lists become empty, proving $n=1$.

\section{The leading coefficient}\label{bsd}
The factor over $K$ has $L(\tw/K,1)=2.834846668322640178\ldots>0$.
Here is a rigorous short computation. Use the conjugate of $\rho_0$, so that the summand at $\alpha$ is $\alpha$ times the lift of $(x+11y)^{15}$ to $\mu_4$ (send 11 to $i$), or zero. Put $c=\pi/\sqrt{61}$ and sum these coefficients times $e^{-ct|\alpha|^2}/(4|\alpha|^2)$ over nonzero Gaussian integers to get $A(t)$. The same theta reflection gives
\[
 L(\bar\rho_0,1)=A(1)+W_0\overline{A(1)},\qquad
 W_0=\frac{A(2)-A(1)}{\overline{A(1)-A(1/2)}}.
\]
The denominator has modulus above $0.01$. Truncate at max-coordinate 20. The $8m$ terms on shell $m$ give total tail at most $2e^{-441ct}/(1-e^{-43ct})$. Taking the squared modulus gives the claimed value with error below $10^{-17}$. Thus the analytic rank over $M$ is four and
\begin{align*}
 L^*&=\lim_{s\to1}(s-1)^{-4}L(\tw/M,s)=L^{(4)}(\tw/M,1)/4!\\
 &=L(\tw/K,1)|L'(\rho_{5,20},1)|^2|L'(\rho_{25,40},1)|^2\\
 &=321.285279713265997068372077\ldots .
\end{align*}

With $P_0=\pi/\operatorname{AGM}(1,\sqrt2)$ the real period of $y^2=x^3-x$, the square lattice for $dx/(2y)$ on the displayed twist has area $a=P_0^2/61^{3/4}$. At a complex place use $|\omega\wedge\bar\omega|$, giving $2a$. For a global model use
\[
 \Omega_M=(2a)^3\left(\frac{\Nm\Delta}{\Nm\Delta_{\min}}\right)^{1/12},
 \quad \Nm\Delta=2^{36}61^{27},\quad \Nm\Delta_{\min}=61^3 .
\]
The differential correction $2^3 61^2$ cancels $\sqrt{|d_M|}$. Only the type III place contributes to $\prod c_v=2$. In these conventions the conjectural equality is
\[
 L^*\ \stackrel{\rm BSD}{=}\quad
 \frac{\#\Sh(\tw/M)\,\Reg_M\,\Omega_M\prod_v c_v}
 {|\tw(M)_{\rm tors}|^2\sqrt{|d_M|}} .
\]

For the high-precision regulator, evaluate on $S=2R$ to enter nonsingular reduction everywhere and divide the resulting height by four. At a finite place use the minimal coordinate $x_v$ and weighted local term
$(\max(0,-v(x_v(S)))/2+v(\Delta_{\min})/12)\log\Nm v$. For denominators use the maximal order above. At infinity let $w$ be the elliptic logarithm in square-lattice coordinates, $0\le\Im w<1$, $q=e^{-2\pi}$ and $z=e^{2\pi i w}$. The local term is
\[
 -\tfrac12 B_2(\Im w)\log q-\log|1-z|
 -\sum_{m\ge1}\log|(1-q^mz)(1-q^m/z)|,
 \qquad B_2(t)=t^2-t+1/6 .
\]
Count each complex place twice and double the total for the log-$x$ convention \cite{Sil}. Repeating with $4R$ checks the normalization. With our choice of $\sigma$,
\[
 h_1=8.8958112716017807497\ldots,\qquad e=-2.9418182543081112409\ldots .
\]
Numerically $\Omega_M/\sqrt{|d_M|}=0.25000643063245400394\ldots$.
The two independently computed quantities $\Reg_M=\det G$ and
$A_M=2L^*\sqrt{|d_M|}/\Omega_M$ begin with the same digits
\[
 2570.21612524521275210768976403431575155073112301392310652759\ldots .
\]
At 100-digit working precision $\Reg_M/A_M-1$ was approximately $-1.7\cdot10^{-100}$. This residual measures numerical agreement. The analytic quotient $A_M/\Reg_M$ is consistent with the square 1, as required by the Cassels--Tate pairing if BSD holds and $\Sh$ is finite.

\section{Two odd primary parts}
Write $E=\tw$ in this section.

\subsection{The inert prime 3}
Over $K$ the curve has CM by $\OO$ and its torsion extension is abelian over $K$ by the rank-one CM action. Since $L(E/K,1)\ne0$, Burungale--Flach \cite[Theorem 1.1 and Corollary 1]{BF} prove the rank-zero formula here. The minimal period area over $K$ is $2a$ by the dyadic change of differential, and $2/\sqrt{|d_K|}=1$. Thus
\[
 \#\Sh(E/K)=\frac{4L(E/K,1)}{2\cdot2a}\in(8,10),
\]
hence it is exactly nine. A second calculation using Euler coefficients and a Bessel series also places the order in this interval.

Let $G=\Gal(M/K)$ and $V=E(M)/E(M)_{\rm tors}$. This step needs only rank four, rank zero over $K$ and torsion of order two. Indeed $H^2(G,E(M))=E(K)/\Nm E(M)=0$, since the norm acts on $E(K)$ by three. Torsion has vanishing higher cohomology. On $V$ the trace vanishes and the characteristic polynomial of $\sigma$ is $(X^2+X+1)^2$. Hence
\[
 H^1(G,E(M))=V/(\sigma-1)V,\qquad |H^1(G,E(M))|=9.
\]

Local restriction is injective everywhere. At the ramified prime over $\vp$ the component group has order two, the smooth identity reduction is additive of characteristic 61 and the formal kernel is pro-61. At the conjugate prime direct counting with $i=50$ gives 50 points over $\F_{61}$. Both local groups over $M$ are uniquely 3-divisible. At an unramified good place, the residue group has zero cyclic $H^1$ by Lang's theorem and inflation. The successive formal quotients are additive residue fields, with vanishing $H^1$ by the normal basis theorem. Passing to the formal group follows by compactness of the nested solution sets for the coboundary equation. Split places require nothing.

Global inflation--restriction and the local injections now give
\[
 0\longrightarrow H^1(G,E(M))\longrightarrow\Sh(E/K)
 \longrightarrow\Sh(E/M)^G\longrightarrow0 .
\]
The two groups on the left have order nine. On $\Sh(E/M)[3]$ the endomorphism $(\sigma-1)^3$ is zero, so any nonzero module would have invariants. This proves $\Sh(E/M)[3]=0$, and the Kummer sequence gives $\dim_{\F_3}\Sel_3=4$.

\subsection{The two primes above 5}
For $s=\pm1$ write $\phi_s=2+si$, $v^4=-s\vp\phi_s$ and $L_s=M(v)$. A generator of $E[\phi_s]$ has coordinates
\[
 x=\vp^2/(sv^2),\qquad y=x(1+i)\vp/v.
\]
Substitution and doubling give $[2](x,y)=[-si](x,y)$. Conversely $v=(1+i)\vp x/y$. The octics of $v$ for $s=+1,-1$ are $X^8+14X^4+305$ and $X^8-34X^4+305$. The extension $L_s/M$ is cyclic quartic by Eisenstein at $\phi_s$. Its generator $\tau:v\mapsto iv$ acts as $[i]$, scalar $r=-2s$ modulo 5. The cubic is inert at 5, so the unique place $\mathfrak P$ above $\phi_s$ has residue field $\F_{125}$ and uniformizer $v$.

Restriction injects $\Sel_{\phi_s}$ into additive characters of the absolute Galois group of $L_s$ with values in $\F_5$ satisfying $f(\tau g\tau^{-1})=rf(g)$, since the restriction degree is four. They are unramified off $\mathfrak P$. Indeed at good primes away from $\phi_s$ the isogeny is étale, so point torsors are unramified. At $\vp$ multiplication by 5 is bijective on local points by the same filtration used above.

At $\mathfrak P$ the dual kernel is étale and becomes constant over an unramified extension. The kernel then becomes $\mu_5$ by Cartier duality. Properness and the finite flat Kummer sequence give a unit class over the enlarged integer ring. The fraction field already contains the fifth roots of unity after this enlargement since the original kernel splits. Adjoining a fifth root of a unit gives, if nontrivial, a cyclic extension of degree five with discriminant exponent at most $5v_{\mathfrak P}(5)=20$ by the polynomial discriminant. Its four nontrivial characters have equal conductors. Conductor--discriminant bounds their exponents by five, and unramified base change preserves positive conductor exponents.

By class field theory we may therefore use the ray group modulo $\mathfrak P^5$. We certify $5\nmid h(L_s)$ below. Thus the relevant characters are determined by local units, modulo the global units. The residue units have order 124. On
$U_j/U_{j+1}$, $U_j=1+\mathfrak P^j$, $1\le j\le4$, the action is $r^j$. Only the first layer contributes, giving at most three dimensions. A global unit with nonzero linear term modulo $v^2$ removes one dimension by raising it to power 124. For each sign the first unit in the accompanying data has this property. In fact for its polynomial in $\theta+v$, the derivative of the numerator after clearing the common denominator reduces modulo 5 and the cubic to 2 for $s=1$ and 4 for $s=-1$. The denominators are prime to 5.

Thus each Selmer dimension is at most two. The free $\OO$-rank is two, giving equality. The coprime CM factors split the Kummer maps globally and locally, so $\dim_{\F_5}\Sel_5=4$ and $\Sh(E/M)[5]=0$.

\subsection{An unconditional class-number certificate}
The numerical class group algorithm suggests class number three in both degree-24 fields. We need only the 5-part, and give the certification to avoid any GRH hypothesis.

The extension $L_s/K$ is cyclic of degree twelve. The cubic ramifies at both primes over 61. The quartic is unramified over 2 by good reduction and the torsion description. Its equation gives total ramification at $\vp,\phi_s$ and no other odd ramification. The tame inertia orders at $\vp,\bar\vp,\phi_s$ are $12,3,4$, giving $|\Delta_s|=4^{12}61^{19}5^9$. There are four roots of unity by degree and ramification. In particular fifth roots would force ramification also at the conjugate of $\phi_s$.

For $\alpha=x+iy$ let $b$ denote the index to base $-2s$ modulo 5. A generator of the character group is
\[
 \eta((\alpha))=i^{d(x+11y)+b(x-2sy)}\zeta_3^{d(\Nm\alpha)} .
\]
Indeed the quartic part kills $i$ since $15+1=16$. The ray group modulo $\vp\phi_s$ is cyclic of order 60 by eliminating the factor at $\phi_s$ with Gaussian units. Its unique quartic quotient gives the required field. The other factor cuts out the cubic. Drop trivial factors before evaluating powers at their primitive conductors. For $j=1,\ldots,6$ the conductor norms are $18605,18605,305,3721,18605,305$.

Let $h_s,R_s$ be the class number and regulator. Taking residues of the zeta factorization gives
\[
 h_sR_s=\frac{4\sqrt{|\Delta_s|}}{(2\pi)^{12}}\frac{\pi}{4}
 \prod_{j=1}^{11} L(1,\eta^j).
\]
Here are details for reproducing the certificate. For $\xi=\eta^j$ with conductor norm $f$ put $c=\pi/\sqrt f$. Splitting the weight-one theta integral and substituting $y\mapsto1/y$ in its lower part gives
\[
 L(1,\xi)=\sum_{\mathfrak a}\xi(\mathfrak a)e^{-cnt}/n+
 Wc\sum_{\mathfrak a}\overline{\xi(\mathfrak a)}E_1(cn/t),
 \qquad n=\Nm\mathfrak a .
\]
Solve at $t=1,2$ for the multiplier $W$ by interval division. The two sums use generators $x>0,y\ge0$. At max-coordinate cutoff 90 the error in each term of this two-sum expression is bounded by
$4e^{-91^2c/2}/(1-e^{-183c/2})$, using $2m-1$ representatives on shell $m$ and $E_1(x)\le e^{-x}/x$. A separate evaluation by summing shifted Gaussian lattices one coordinate at a time agrees.

The exact inputs for each sign give the polynomial of $\theta+v$ and eleven rational polynomials in this generator, in ascending coefficient order. Check the first polynomial by resultant and irreducibility. For each proposed unit the multiplication matrix has integral characteristic polynomial of constant term one. Compute the absolute determinant $R'_s$ of twice the log absolute values at eleven of the twelve complex places. The omitted row corresponds to one conjugate pair. The results are
\[
 R'_+=31298291097499.23119\ldots,\qquad
 R'_-=25048930677513.29905\ldots .
\]
In each case $R'_s=m_sR_s$ with $m_s$ the unit index modulo torsion. Friedman's bound \cite[Thm.~3.4]{Paz} gives $R_s\ge4(0.0031)e^{0.241\cdot24}>4.03$. Thus $m_s<7.8\cdot10^{12}$. With 420-bit ball arithmetic we obtain $|h_sR_s/R'_s-3|<10^{-20}$. The integer $h_s-3m_s$ therefore vanishes.

Finally reduce the eleven units at the simple roots of the defining polynomial modulo 281 and 541, omitting primes dividing denominators. Raise to $(q-1)/5$ and record exponents relative to a generator of $\mu_5(\F_q)$. The resulting column rank is eleven for each sign, also independently at 1301. A fifth-power relation modulo torsion would give a relation in every row. Hence $5\nmid m_s$ and $5\nmid h_s$. This proves precisely the class bound used above.

Any nonzero primary group contains an element of prime order. Together with the descent at 2 this proves the primary assertions for $\tw$.

\section{The second block}\label{minus}
Here $E=E'_-$ and $D'=-i\,61^2\vp=18605-22326i$. Two changes matter for the arithmetic. The dyadic place is now bad, and the base field already contributes a group of order 25 at 5.

\subsection{The point and the descent}
Put $z=(\theta^2+\theta)/3$ and $u=3+5\theta-z+i(24+7\theta-10z)$. The square class $e_2$ gives $x=e_2(u/z)^2$. Explicitly take $P=(x,y)$ with
\begin{equation}\label{minuspoint}
\begin{aligned}
27x&=9261-2988i-(1215+1226i)\theta-(648+296i)\theta^2,\\
81y&=455121-251442i-(148901+671i)\theta+(-57584+21472i)\theta^2 .
\end{aligned}
\end{equation}
Reduction modulo the cubic verifies the equation and
$(\sigma x-x)(\sigma^2y-y)=(\sigma y-y)(\sigma^2x-x)$ with distinct abscissae. Thus $\Tr P=O$. Above 37 the reductions at $i=6,31$ have orders 26 and 40. As before torsion injects, so it is exactly $\langle T\rangle$. The trace-zero point is non-torsion and generates a rational space of dimension four under $i,\sigma$.

In the $\lambda=1+i$ descent of Section~3 add $\bar\vp$ to the five square classes there. Again $v(x)$ is even above 2. At $\bar\vp$ the valuation of $D'$ over $M$ is six. An odd valuation of $x$ would have to be three, since otherwise the smaller valuation on the right of the equation would be odd. Cancellation would then require $D'/61^2$ to be a square in the residue field, whereas it reduces to the nonsquare $10$. This removes $\bar\vp$. At $\vp$ the valuation is nine and the image is $\{1,-D'\}$, imposing the independent condition on $i$ as before. Thus $\dim\Sel_\lambda\le3$. The points force equality, rank four and rank zero over $K$. We obtain $\Sh(E/M)[2^\infty]=0$ and $\dim\Sel_2=5$, including the torsion contribution.

\subsection{Identification of the four characters}
For clarity the entries below give the minimal discriminant valuation, Kodaira type and Tamagawa number from Tate's algorithm on the displayed equation.
\[
\begin{array}{c|ccc}
 &1+i&\vp&\bar\vp\\ \hline
 K&(12,\mathrm{II}^*,1)&(9,\mathrm{III}^*,2)&(6,\mathrm I_0^*,2)\\
 M&(12,\mathrm{II}^*,1)&(3,\mathrm{III},2)&(6,\mathrm I_0^*,2)
\end{array}
\]
Indeed the valuations of $D'$ at the two odd primes over $M$ are nine and six. Scaling by the second and first powers of local uniformizers respectively leaves valuations one and two. The nonsquare above accounts for the nonsplit pair of roots in type $\mathrm I_0^*$. At 2 the extension is unramified of odd degree.

The conductor exponents over $K$ are $4,2,2$. The conjugate CM character $\rho_0$ therefore has conductor $(122)$. On $\alpha=a+bi$ prime to it write
\[
 \rho_0((\alpha))=\bar\alpha\,(-1)^b i^{m d(a+11b)+n d(a-11b)} .
\]
The sign is the nontrivial character modulo 2. Both exponents are nonzero modulo four, and killing the unit $i$ requires $15(m-n)+2\equiv1\bmod4$. Of $(2,1),(3,2)$ only $(3,2)$ gives the traces $4,-4$ counted at $i=2,3$ over 5. This gives the label $(45,30)$ with the dyadic sign.

For $(25,10),(5,50)$ the ninth powers give this same quartic twist $\kappa=\rho_0/\bar\psi$, since $9(A-B)-1\equiv2\bmod4$ on the primary multiplier. The fourth powers are $\omega^2,\omega$ respectively. With $\nu^4=D'/34^2$, the map $j$ of Section~3 thus identifies the points over $M$ with the $\kappa$-space over $M(\nu)$, the field cut out by $\chi'$. The quartic degree follows from the odd valuation at $\vp$. For $\xi=\zeta_3^2,\zeta_3$ the projections are
\[
 \frac13\sum_{k=0}^2\xi^{-k}j(\sigma^kP)
 \quad\text{in the complexified point space}.
\]
Indeed $\sigma$ is Frobenius at norm five and $d(5)=22$. Both projections are nonzero since $P,\sigma P$ are independent over $K$ and $\Tr P=O$. Conjugation of the field and the CM action gives the dual labels $(50,35),(10,55)$, respectively, in the conjugate realization. The same projection argument applies to the first block after killing torsion.

\subsection{Height and index}
Use $\mathfrak q=(2+i)$, where $i=3$, $D'=2$ in $\F_5$ and the cubic is irreducible. The group law on the special fibre gives Frobenius $[-2-i]$, and $\theta^5=\sigma\theta$ there. For $W=(-2-i)R-\sigma R$ we now have
\[
 H(W)=4H(R)+2\langle iR,\sigma R\rangle\le(4+\sqrt3)H(R).
\]
The two contributions to $h(x(W)/\sqrt{D'})$ in Section~4 persist. The point reduces to $O$ over $\mathfrak q$ and lies in the identity component over $\vp$, of type III. The scaled duplication estimate is unchanged. Hence the same $B=1.3070824317\ldots$ works. Returning to $x$ costs at most $(15/2)\log61$, so $|H-h(x)|<36$.

With the notation $h_1,e,G$ of Section~4 the six exact doublings with error $36/4^6$ give
\[
 0<\sqrt{\det G}=3h_1^2/4-e^2<191,\qquad
 n\le 2\sqrt{\det G}/B^2<223
\]
using the unrounded enclosures. The same scalar-action test leaves
\[
 2,3,5,7,11,13,37,61,73,97,109,157,181,193 .
\]
For each $p$ in this list, stack the reduction maps on the four generators to $E(\F_q)/pE(\F_q)$ at split good primes $37\le q\le15737$, adding $T$ at 2. To give coordinates, start with the subgroup of multiples and adjoin one outside element at a time, numbering its $p$ cosets. The resulting matrices have rank four for every odd $p$ and five at 2. This excludes every index divisor, so $n=1$.
\subsection{Base value and analytic rank}
Put $a=P_0^2/61^{5/4}$, the area for the displayed equation. The product of the component orders and the squared torsion order both equal four over either field. Over $K$ the equation is minimal and $\Omega_K/\sqrt{|d_K|}=a$. Evaluate $\rho_0$ by the Gaussian sum and the central series of Section~2 at $F=122$, with norm cutoff 14500. For $c=\pi/122$ the omitted tails together are at most $4e^{-14501c}/(1-e^{-c})$. Outward rounding gives
\[
 9.07412306250<L(E/K,1)=|L(\rho_0,1)|^2<9.07412306251,\qquad
 224<L(E/K,1)/a<226 .
\]
The CM action over $K$ again gives an abelian torsion extension. Applying Burungale--Flach \cite[Theorem 1.1 and Corollary 1]{BF} as in Section~6 gives the integer $\#\Sh(E/K)=L(E/K,1)/a=225$. This step is rigorous.

Artin formalism gives the base factor and the two cubic twists with their complex conjugates. By the exact vanishing proof of Section~2 and the derivative enclosures \eqref{balls}, the order over $M$ is exactly four, with
\[
 L^*=L(E/K,1)|L'(\rho_{25,10},1)|^2|L'(\rho_{5,50},1)|^2 .
\]
\emph{Remark.} A Coates--Wiles/Rubin approach would seek to deduce vanishing from the point projections via a componentwise finiteness theorem for nonzero values. Neither analytic rank calculation uses this implication.

\subsection{The primary parts at 3 and 5}
The cohomology argument of Section~6 applies at 3. At all three bad primes the additive residue groups, formal kernels and component groups have bijective multiplication by 3. The other local arguments are unchanged. The kernel of restriction has order nine by the action of $\sigma-1$ on the free quotient. This exhausts the 3-part of 225. Since $H^2(G,E(M))=0$ for $G=\Gal(M/K)$, there are no invariant 3-classes over $M$, hence no 3-primary part. Here the cohomology calculation requires only the ranks and torsion, independently of saturation.

At 5 keep $\phi_s=2+si$ for $s=\pm1$, but take
\[
 v^4=61s\bar\vp\phi_s,\qquad F_s=K(v),\qquad L_s=M(v).
\]
For $t=(1+i)61/v$, $x=t^2/(2si)$, direct substitution and doubling give $Q=(x,tx)\in E[\phi_s]$ with $[2]Q=[-si]Q$. It recovers $v$, and $\tau:v\mapsto iv$ acts as $i$ on $Q$. The valuation at $\phi_s$ gives degree four over $M$.

We first certify that $\operatorname{Cl}(L_s)[5]$ has trivial cubic action. Relative to Section~6 the fourth power has changed by $-\bar\vp^2=(i\bar\vp)^2$. Thus multiply the old character $\eta$ by
\[
 (-1)^y(-1)^{d(x-11y)}\qquad(\alpha=x+iy).
\]
Indeed $i\bar\vp=5+6i$ is square modulo 2 but not modulo 4. The integral element $(1+\sqrt{i\bar\vp})/(1+i)$ gives dyadic discriminant exponent two, and any further index gain would require a square modulo 4. The odd conductor is $\bar\vp$, so the indicated quadratic character has exactly the required local factors. The conductor norms for powers one through six are now
\[
 74420,\quad18605,\quad74420,\quad3721,\quad74420,\quad305 .
\]
Consequently $|\Delta_s|=2^{36}5^9 61^{21}$ by conductor--discriminant. There are four roots of unity by the same degree and ramification test, since the unique quadratic subextension over $K$ ramifies at $\phi_s$.

Use the class number calculation of Section~6 with these characters, 600-bit balls and shell cutoff 140 (replace $91,183$ by $141,283$ in the tail bound). The eleven units for each sign pass the same integral characteristic polynomial test and their reduction matrices have rank eleven modulo 5. Their regulators satisfy $0<R'_s<4\cdot10^{15}$. With $m_s=R'_s/R_s$, Friedman's bound $R_s>4.03$ gives $m_s<10^{15}$. We obtain
\[
 |h_+/m_+-312|<10^{-20},\qquad |h_-/m_--120|<10^{-20}.
\]
Multiplying by the indices proves both equalities with zero error by integrality. Since $5\nmid m_s$, the 5-parts have orders one and five respectively. A group of order three acts trivially on either. This certifies the required class bound without GRH.

For the dual isogeny $\phi_{-s}$ restrict to $L_s$ and pair with $Q$. Restriction is injective by the degree four, and the perfect pairing identifies the image with a subspace of $L_s^\times/L_s^{\times5}$ of $\tau$-eigenvalue $-2s\bmod5$. This map commutes with $G$ since $Q$ is defined over $F_s$. Valuations are multiples of five. At good places the point torsor extends over the valuation ring by properness and the finite flat isogeny. Pairing with the integral dual section gives a class in flat $H^1$ of $\mu_5$ over that ring, hence a unit class even above 5. At bad places multiplication by 5 is bijective on local points.

The resulting space is an extension of a subgroup of $\operatorname{Cl}(L_s)[5]$ by unit classes. Project to the kernel of cubic trace, an exact operation since 3 is invertible modulo 5. The class term disappears. By Dirichlet's theorem the rational unit representation is the regular representation of $C_4\times C_3$ on the twelve complex places minus the trivial line. There is no 5-torsion in the units. The quartic eigenprojector and cubic averaging projector are integral over $\Z_5$, so the eigenpart still has dimension three modulo 5 and its invariant part dimension one. This leaves at most two trace-zero dimensions for each isogeny, both supplied by points.

Thus $\Sh(E/M)[5]$ is invariant. The same holds for the entire 5-primary group, since any nonzero trace-zero summand contains an element of order five. Restriction and corestriction compose to multiplication by three or to the norm, giving
\[
 \Sh(E/M)[5^\infty]=\operatorname{res}\Sh(E/K)[5^\infty]\simeq(\Z/5\Z)^2 .
\]
The last assertion follows from order 25 and the perfect alternating Cassels--Tate pairing over $K$. In particular $\dim\Sel_5=6$. This proves the assertions of Theorem~\ref{main} at 2, 3 and 5. Section~\ref{range} treats the remaining primes in the stated range.

\subsection{Numerical comparison over the sextic field}
The minimal discriminant correction to the volume is $61^3$, so
$\Omega_M/\sqrt{|d_M|}=(2a)^3 61^3/(8\cdot61^2)=61a^3$.
Using the local heights of Section~\ref{bsd} on doubles and checking again on quadruples gives
\begin{align*}
 H(P)&=16.22141416337574218\ldots,&
 e&=-2.70476523028359262\ldots,\\
 \Reg(E/M)&=36113.28341639449750\ldots,&
 L^*/(61a^3)&=902832.08540986243766\ldots .
\end{align*}
The quotient $L^*/(61a^3\Reg(E/M))$ agrees with 25 to more than 100 decimal digits. This is a high-precision numerical comparison without interval certification over $M$. The proved subgroup already accounts for the predicted order.

\section{Primary parts through 20,000}\label{range}
Write $t=0,1$ for the plus and minus twists, $f=61\cdot2^t$ and
$A:y^2=x^3-x$. The invariant part of $\Sh(E/M)[p^\infty]$
vanishes for $p\ge7$ by restriction and corestriction, since
$[M:K]=3$ and the base orders are 9 and 225.

\subsection{Labels and small primes}
Use the integers $W$ of the quadratic unramified extension $D_p$
of $\Q_p$. For $\beta=x+iy$ write $u_1=x+11y$, $u_2=x-11y$.
With the logarithms modulo 61 of Section~1 and images $I,Z$ of
$i,\zeta_3$, set
\[
 \chi(\beta)=(-1)^{ty} I^{d(u_1)+2t d(u_2)}
 Z^{d(u_1)+d(u_2)}\qquad(\beta\in(\OO/f)^\times).
\]
The two choices of each root give four labels. By the generator
formulas above and the norm cubic character of $M/K$,
$\eta((\beta))=(x+Iy)\chi(\beta)$ on prime-to-$fp$ ideals.
In particular $\chi(i)=I^{-1}$. These are the CM characters times
the nontrivial cubic characters. Their Tate duals
$\delta=\omega_{\rm cyc}\eta^{-1}$ exchange $(I,Z)$ with
$(-I,Z^{-1})$. For $\eta=b\lambda$ with $b$ a CM character and
$\lambda$ cubic, the $\eta$ part over $K$ means the
$(b,\lambda^{-1})$ part over $M$ by restriction and twisting.
Write $T_\eta=W(\eta)$ and $A_\eta=T_\eta\otimes_W D_p/W$,
and similarly for $\delta$. Each projected point lattice has
rank one with generator $P_\eta$ or $P_\delta$, the projection of
the corresponding $P$, by the basis and torsion trace above.

For $7\le p\le149$ reduce the labels modulo $p$ and let $F$ be
the cyclic field cut out by $\bar\eta$. We use
\[
 \dim_{\F_{p^2}}\Sh_\delta[p]\le
 \dim_{\F_{p^2}}(\operatorname{Cl}(F)[p]\otimes_{\F_p}\F_{p^2})_{\bar\eta}
\]
with scalars extended on the left. Restriction to $L=M(E[p])$
is injective since its degree over $K$ divides $3|(\OO/p)^\times|$.
Pairing with the complementary CM line by the Weil pairing embeds
the Selmer component into the $\bar\eta$ part of $L^\times/L^{\times p}$
by Kummer theory. Valuations vanish modulo $p$. At good places
away from $p$ use unramifiedness, and at good places above $p$
pair the flat Kummer class with an integral torsion section to get
a flat $\mu_p$ class. At additive places away from $p$ the reduction
filtration and component numbers give zero local point quotient.
At $p=61$ first adjoin the fourth root of the twist parameter and use
good reduction of $A$, then descend valuations by the prime-to-61
ramification index. Norm and extension descend the virtual units
to $F$. Neither the trivial nor the cyclotomic residual character
can be $\bar\eta$, since otherwise a CM line or its partner would
give $p$-torsion over $M$. The unit representation over the imaginary
quadratic base is regular minus trivial modulo roots of unity, so
units contribute one line. The point lattice subtracts one line
in the Selmer sequence, proving the bound.

Let $e$ project to the Teichm\"uller lift of $\bar\eta$. Rubin's
semisimple elliptic-unit theorem \cite[Thm.~3.3]{Rubin}, with
conventions as in \cite[\S4]{OV}, identifies the lengths of
$e(W\otimes\operatorname{Cl}(F))$ and
$e(W\otimes(\OO_F^\times/C_F))$, where $C_F$ denotes elliptic units.
Here $K$ has class number one and $p\nmid4[F:K]$ since
$[F:K]\mid p^2-1$. The conjugate split factors of a rational
$p$-adic character have equal length. Thus one projected elliptic
unit nonzero modulo $p$ suffices.

Take $\mathfrak m=(f)$ times the prime selected by $I$ above $p$
(the whole $(p)$ if inert), omitting the extra factor for $p=61$.
The character factors through this ray group. For $g=2+si$,
$s=\pm1$, put $C=si/g$. The four nonzero points of $A[g]$ have
$x^2=C$ by duplication. Hence the inverse Robert function is
$x^2-C$ up to a constant by its divisor
\cite[Def.~3.2 and Prop.~3.3]{JLK}. For a generator $Q$ of
$A[\mathfrak m]$ the certificate tests
\[
 \sum_{\beta\in(\OO/\mathfrak m)^\times/\mu_4}
   \bar\eta((\beta))^{-1}\ell_q\big(x([\beta]Q)^2-C\big)\ne0,
\]
where $\ell_q$ records the exponent of the $(q-1)/p$ power in
$\mu_p(\F_q)$. The scripts exhibit the torsion generator at a split
auxiliary prime $q\equiv1\bmod p$ away from $2,3,5,61,p$.
Prime-to-$q$ torsion lifts uniquely and Frobenius fixes the
generator, hence fixes the ray field by CM reciprocity. The sum
is the norm to $F$ followed by the unnormalized projector.
Taking a further $(\sigma-1)$ power with
$\bar\eta(\sigma)\ne1$ removes constants and gives an elliptic
unit without changing nonvanishing. A global $p$-th power could not
pass. Both implementations give witnesses for all 188 rows of
\texttt{small.csv}. For inert primes one choice of $I$ suffices
by coefficient Frobenius. This proves the assertion for these
32 primes, since any nonzero primary group has nonzero $p$-torsion.

\subsection{Specializing the elliptic-unit theorem}\label{spec}
For the rest of the proof $p>150$. Write $S$ for the places over
$fp$ and infinity, and $H^j_S$ for ordinary Galois cohomology over
$K$ unramified outside $S$. We spell out a specialization of known
results of Rubin, Johnson-Leung--Kings and Burungale--Flach
\cite{Rubin,JLK,BF}. We make no claim of novelty for the identity.
Let $B_\eta$ be the projected product of the $p$-completed point
groups over $M$ above $p$, extended to $W$. Write $d_\eta$ for
the length of its torsion-free quotient modulo the local point
line, $b_\eta$ for its torsion length and $i_\eta=d_\eta+b_\eta$.
Put $s_\eta=\operatorname{length}_W\Sh_\eta[p^\infty]$,
allowing infinity. For the normalized elliptic-unit class one has
\begin{equation}\label{special}
 z_\delta=m_\delta\kappa(P_\delta),\qquad
 v_p(m_\delta)=i_\eta+s_\eta,\qquad v_p(0)=+\infty .
\end{equation}

Indeed $B_\eta$ has rank one by formal logarithms and the normal
basis theorem. Its projected point has nonzero logarithm. At a
matching CM embedding take a common multiple of $P,\sigma P$
inside the exponential neighbourhood. Their logarithms are
independent over $\OO$ by the basis theorem and exponentiation,
hence over the algebraic numbers by \cite[Thm.~2.2]{FP}.
The cubic projection is a nontrivial algebraic combination of
these logarithms since the trace is torsion. This proves
$i_\eta<\infty$.

Write $\kappa$ for the Kummer map. Let $R_\eta$ be the kernel of localization of $H^1_S(A_\eta)$ at
all finite places of $S$. At good places outside $S$ the discrete
unramified condition is zero by the Euler roots. At places in $S$
away from $p$ the discrete point condition is zero. On the global
point term localization at $p$ is onto the local point term after
tensoring with $D_p/W$, with kernel length $d_\eta$. Subtracting
a point class from a Selmer lift thus gives
\[
 0\longrightarrow W/p^{d_\eta}W\longrightarrow R_\eta
 \longrightarrow\Sh_\eta[p^\infty]\longrightarrow0 .
\]
Poitou--Tate duality \cite[I.4.10]{ADT} at finite levels and
exact inverse limits give
\[
 0\longrightarrow R_\eta^\vee\longrightarrow H^2_S(T_\delta)
 \longrightarrow\bigoplus_{v\in S_f}H^0(K_v,A_\eta)^\vee
 \longrightarrow0 .
\]
Global invariants vanish. The nontrivial cubic inertia at both
61-primes cannot cancel a quartic or quadratic factor, and the
dyadic sign is nontrivial when included. The remaining invariants
give exactly the local torsion by restriction and averaging.
Thus the middle length is $i_\eta+s_\eta$.

Use the characterwise main conjecture
\cite[Thm.~5.2 and Cor.~5.3]{JLK} in the determinant formulation
\cite[Thm.~4.1]{BF}, retaining the Euler factors for the full
modulus $(fp)$. This applies also at inert primes. We do not use
the nonzero-value descent of \cite[Prop.~4.1]{BF} here.
The Gaussian units inject modulo 61 and the finite part of the ray
tower has order prime to $p$, by the ray group formula.
Use arithmetic Artin symbols, evaluating group elements at $\eta$
in the inverse tautological module twisted by $\omega_{\rm cyc}$.
The specialized action is $\delta$. Normalize the auxiliary
system by $(\Nm\mathfrak a-\sigma_{\mathfrak a})^{-1}$, a unit
for suitable $\mathfrak a$ since $\bar\eta\ne\bar\omega_{\rm cyc}$.

On this branch over $W[[\Z_p^2]]$ the perfect complex reduces
by derived base change to the corresponding coefficient complex
\cite[eq.~(39)]{BF}. Residual $H^0=0$ and cohomological dimension
two give a minimal representative in degrees one and two, of
ranks $n+1,n$ by the Euler characteristic. Generically $H^2=0$.
The inverse determinant generator maps to the signed maximal
minors of the differential up to a unit, by expansion along a row.
The determinant theorem identifies this vector with the elliptic-unit
system, integrally since the kernel embeds in a free module.
Specialization commutes with taking minors. If rank drops, all
minors vanish. Otherwise the specialized kernel is a line generated
by the primitive point class (its reduction stays nonzero over
$M$), and Smith form gives the cokernel length as the valuation
of its scalar. This proves \eqref{special} in both cases.

Also $s_\eta=s_\delta$ without a finiteness assumption.
Indeed the rational dimension of $H^2_S(T_\delta)$ is the
divisible corank on $\eta$. The Euler characteristic adds one
for $H^1$. Away from $p$ local rational cohomology at finite
places of $S$ vanishes by inertia and duality. At $p$ the opposite
point spans the entire opposite finite line. Global reciprocity
and local Tate duality therefore put every global first class in
the finite condition. Its dimension by Kummer is one plus the
divisible corank on $\delta$, so the coranks agree.
Cassels--Tate duality on the quotients by divisible subgroups
pairs these same labels by the Rosati involution and Galois
invariance. This proves equality of lengths.

\subsection{From the system to a torsion sum}
Take $B$ generating $A[f]$ and $T_n$ generating $A[p^n]$ over
$\OO$. Put $F_0=K(A[f],M,\sqrt[4]{d})$ for the twist parameter
$d$, and $F_n=F_0(A[p^n])$. These fields are abelian over $K$,
$[F_0:K]$ is prime to $p$, and $F_n$ contains the ray field of
modulus $(fp^n)$ by CM reciprocity. In additive notation for
multiplicative groups tensored with $W$, take the function $u$
normalized at the origin to have value one and divisor
\[
 \mathcal D=\tfrac14\sum_{\beta\in(\OO/f)^\times}
    \chi(\beta)^{-1}(-[\beta]B).
\]
Parentheses denote point divisors. This degree-zero divisor
becomes principal since $f$ kills its class and is a unit in $W$.
With weights in the differential embedding, modulo $p^n$-th
powers the restriction of $z_\delta$ after untwisting is, up to a unit,
\[
 H_n^{\rm full}=\sum_{a\in(\OO/p^n)^\times}
       a^{-1}u([a]T_n).
\]
Indeed Shapiro specialization followed by restriction of
corestriction sums all Artin translates with inverse $\eta$
weights. The ray generator is $B+T_n$ and the four associates
account for the factor $1/4$. There is no division by the wild
group order. For clarity take $g=2\pm i$ with $5-\eta((g))$ a
unit. If both failed, $(2\pm I)^{12}=1$ modulo $p$, impossible
since $(2+i)^{12}-1=11752-10296i$ and the coefficient gcd is 104.
The inverse Robert function $F_g$ used above gives a translated
product
\[
 \tfrac14\sum_\beta\chi(\beta)^{-1}
 [F_g(X+[\beta]B)/F_g([\beta]B)]
\]
of divisor $\chi(g)[g]^*\mathcal D-5\mathcal D$ by reindexing.
Evaluation with the indicated $a$ weights gives
$(\eta((g))-5)H_n^{\rm full}$, while expansion gives exactly the
weighted ray sum since the constant terms cancel. This proves
the comparison with the normalized system of \cite[\S3.2]{BF}.
In particular the sum is divisible through precision
$\min(n,i_\eta+s_\eta)$.

\subsection{The divided local test}\label{sec:divlocal}

Take $p>150$ and orient a pair by choosing the differential
embedding of $K$ at a place $w\mid p$ for $\eta$. At a split prime
$\eta$ is formal at $w$ and \'etale at the other place $v$.
At an inert prime we recover the other CM embedding by conjugating
coefficients. Retain the tame character $\chi$ of $\eta$, the
generator $B$ of $A[f]$, and the normalized tensor $u$ above.
For invariant differentiation $\partial$ dual to $\omega_A=dx/(2y)$ put
\[
 W_m(\nu)=\frac{1}{4m!}\sum_{\beta\in(\OO/f)^\times}
 \nu(\beta)^{-1}\partial^{m-1}\zeta([\beta]B),\qquad m>1.
\]
Here $\zeta$ is the Weierstrass zeta function of $A$, so that
$\partial\zeta=-x$ makes the formula algebraic. In additive logarithm
coordinate $z$ the coefficient $[z^m]\log u$ is $W_m(\chi)$.
Indeed $g=(d\log u)/\omega_A$ differs from the correspondingly weighted
sum of translated zeta functions by a constant, by degree zero and
comparison of residues. Changing $B$ multiplies the value by a unit.

\begin{lemma}\label{lem:divided}
The following local quantities are integral. In each case a unit implies
$s_\eta=0$, with no primitivity assumption on either point.
\[
 \begin{array}{c|c}
 p\text{ split} & W_p(\chi)\\
 p\text{ inert} & W_p(\chi^p)
 \end{array}
\]
At a split prime one can use $\chi^p$ instead by permuting the cubic
labels, since $p\equiv1\bmod4$.
\end{lemma}

\begin{proof}
\emph{The one-place sum.}
Write $d_\eta$ for the free local index length, $b$ for the torsion
length, $i_\eta=d_\eta+b$, and $s=s_\eta$. Use $q=\Nm w$ and
$e=q-1$. Let $X_n$ generate $A[w^n]$ over $\OO$ and put
\[
 H_n=\sum_{a\in(\OO/w^n)^\times}a^{-1}U_n(a),\qquad
 U_n(a)=u([a]X_n).
\]
Weights use the chosen embedding and evaluations use additive tensor
notation over $F'_n=F_0(A[w^n])$, modulo $p^n$-th powers.
We need $H_n=0$ modulo $p^t$ for $n\ge 2t$ if $d_\eta+s\ge t$.
At inert primes this is the full sum and $b=0$ by supersingularity.

At split primes let $\gamma$ generate $v$ and
$\lambda=\chi(\gamma)\gamma_w$ be the unramified Frobenius value
of $\eta$ there. Thus $b=v_p(\lambda-1)$. At level $N\ge n+t+b$
the full sum over the two coordinates is
$\lambda^{N-1}(\lambda-1)H_N$ for corresponding generators.
In fact summation in the second coordinate subtracts the sums over
$A[v^{N-1}]$ from those over $A[v^N]$. The product on a fibre of
$[\gamma]^j$ is determined up to a constant by pushing forward the
divisor, giving $\chi(\gamma)^j$ by reindexing. Reindexing the first
coordinate gives $\gamma_w^j$ and odd weights remove constants.
By the full comparison the product vanishes through precision $t+b$.
Cancel $p^b$ in the full field, where $\mu_{p^N}$ supplies $p^t$-th
roots of any residual $p^b$-th roots of unity. Grouping by residues
modulo $w^n$ now gives the restriction of $H_n$ modulo $p^t$ by the
same fibre rule, using compatible images of both generators.
Changes of generators scale these sums by units.

Restriction here is injective on the required eigenspace. Indeed
$H_n$ transforms by $\eta$ by reindexing and the normalization of $u$.
After Kummer and twisting by $\eta^{-1}$ the coefficients are
$T_\delta/p^t$, where $\delta=\omega_{\rm cyc}\eta^{-1}$.
Over each abelian division field the invariant cohomology in degree one
identifies with base cohomology by inflation--restriction. On the
coefficient invariants either the module is zero or the abelian quotient
has a central element whose scalar differs from one by a unit, killing
the outer cohomology groups. Take inertia at $v$ in the split case and
a nontrivial opposite fundamental character value in the inert case.
This proves the assertion over $F'_n$ itself.

\emph{Division and reciprocity.}
Suppose $s>0$. Take $t=d_\eta+1$, $n=2t$, and set
\[
 Z_t=\sum_a a^{-1}\frac{a^{-e p^{t-1}}-1}{p^t}U_n(a)\pmod {p^t}.
\]
The weights are integral and independent of lifts modulo $p^{2t}$.
For an action on $X_n$ by $r$, reindexing transforms this to
\[
 \eta(\sigma)\left(r^{e p^{t-1}}Z_t+
 \frac{r^{e p^{t-1}}-1}{p^t}H_n\right)
 =\eta(\sigma) Z_t\pmod {p^t}.
\]
It therefore descends after twisting as above. It is unramified
outside $2,61,p$ by disjoint reduction of the tame and division
sections. Functions of divisor $f$ times differences of tame sections
are units there on evaluation, since normalization at zero removes
vertical components.

Pair globally with the $\eta$ point. Away from $p$ the terms vanish
by unramifiedness or local duality and the Euler characteristic at
$2,61$. Indeed the ramified factors there have nontrivial prime-to-$p$
inertia on both lines, and in the good dyadic case the residue field
over $M$ has size at most eight, so Hasse excludes $p$-torsion.
In the split case the point at $v$ is unramified by \'etaleness.
Over the unramified completion of $F'_n$ there, the divided class is
Kummer of units, since $w$-division remains disjoint from the tame
support. Every unramified point class is a corestriction of an
unramified class over that completion. For an unramified module $C$
and residue degree $l$ the transfer is the natural surjection
$C/(\mathrm{Fr}^l-1)C\to C/(\mathrm{Fr}-1)C$. The projection formula
and local reciprocity therefore give zero at $v$ as well.

At $w$ the point is $p^{d_\eta}$ times a primitive generator up to a
unit. Cancel that power in the vanishing pairing modulo $p^t$.
The reduction of $Z_t$ modulo $p$ must be a local $\delta$ point
class. Here the two Kummer conditions are exact annihilators by Tate
duality for the curve, descent of degree prime to $p$, and the dual
CM and cubic projectors, using the perfect unramified trace on $W$.
At split $p$ this point class is unramified.

\emph{Local coordinates and the linear coefficient.}
Enlarge the unramified base $J/K_w$ to contain the tame data and the
coefficient field. Let $\pi$ be the CM Frobenius of $A$ at $w$,
equal to $-p$ at an inert prime since the trace over $\F_p$ is zero.
Use a strict Lubin--Tate coordinate $X$ for which
\[
 [\pi](X)=\pi X+X^q,\quad
 \tau_1^e=-\pi,\quad [\pi](\tau_{n+1})=\tau_n,\quad
 L_n=J(\tau_n).
\]
This follows from the Lubin--Tate isomorphism theorem since $[\pi]$
reduces to $q$-Frobenius (Milne, \emph{Class Field Theory}, Ch.~I,
\S\S2--3). Teichm\"uller units $\Delta$ act linearly. Write
$\epsilon=e^{-1}\sum_{a\in\Delta}a^{-1}[a]$ and
$R(X)=\epsilon u(X)$ on principal series tensored with $W$.
The invariant differential is normalized by $z=X+O(X^q)$.

We record the point filtration at inert primes. Put $h=e+p$.
Over $L_1$, with $v(\tau_1)=1$, point Kummer coordinates modulo
$p$ have representatives of grade at least $h$, where grade means
valuation of the unit minus one. Indeed reduction gives no $p$-part
and by the formal logarithm only formal points of depth one over $J$
need be considered. A division parameter $Y$ has $v_p(Y)=1/q$,
giving a totally ramified extension of $L_1$ of degree $q$ with
translations by $A[p]$. In its integral normalization $Y$ has value
$e$ and every nonidentity translation displaces it by value $q$.
Thus the uniformizer $\tau_1/Y$ has displacement value two.
Every degree-$p$ quotient has break one by compatibility of upper
numbering with quotients. In the Kummer filtration remove grades $m$
divisible by $p$ below $h+1=p(p+1)$ by dividing by
$(1+c\tau_1^{m/p})^p$ with a suitable residue lift $c$. For
$m<h+1$ with $p\nmid m$, a $p$-th root $y$ of a unit of grade $m$ has
$v(y-1)=m/p$. The uniformizer $(y-1)^a\tau_1^b$, $am+bp=1$,
has displacement value $1+h+1-m$ since $\zeta_p-1$ has value $h+1$
upstairs. Break one forces grade $h$. This applies to every scalar
coordinate and hence to their sums.

The following argument for $g(0)=0$ in characteristic zero is
independent of the assumption $s>0$. Fix the algebraic label and
vary the inert prime, choosing the matching embedding. At each such prime
the full sum at level one is a point multiple modulo $p$.
Restriction from $L_1$ to $L_n$ is injective modulo $p$ on the
$\epsilon$ part, since the Kummer kernel embeds into homomorphisms
from the relative group to $\mu_p$, of tame exponent $p+1$ by
abelianity and the determinant. Thus $eR(\tau_1)$ has no first digit
modulo powers by the preceding filtration. Its differential embedding
has first digit $eg(0)$. For each fixed algebraic label this gives
zero reduction at infinitely many inert primes, proving the assertion.

\emph{The split contradiction.}
Modulo $p$ the divided weight reduces to
$a^{-1}(a^{-e}-1)/p$ by binomial expansion. It factors through
level two. Group fibres as before with compatible tame generators.
The resulting level-two sum transforms by $\eta$ modulo $p$ since
$H_2=0\bmod p$ by the one-place argument with precision one.
Its descent agrees with that of $Z_t\bmod p$ by global injectivity.
Thus this smaller class must already be unramified at $w$.

In the chosen embedding the projected logarithmic derivative is
\[
 \frac{d\log R}{\omega_A}=\frac1e\sum_{a\in\Delta}g([a]X)
   =\sum_{j\ge1}b_j X^{je}.
\]
It vanishes at $\tau_1$, since summing $g$ on the $\pi$-kernel
gives $\pi\chi(\pi)g(0)$ by differentiating the fibre identity.
Hence $b_1=pW_p(\chi)\equiv\pi b_2\bmod\pi^2$, proving integrality.
In an integral $\Z_p$-basis of the external $W$, every component of
$R$ has form $1+C X^p+L X^{2e+1}+O(X^{2p})$, since only degrees
$1\bmod e$ occur in its logarithm and the linear term vanishes.
After applying the coefficient embedding, $C=W_p(\chi)$ and
$(2e+1)L\equiv b_2\bmod p$ since $z'(X)$ is integral.
If $W_p(\chi)$ is a unit, some component has $L$ a unit.

At $\tau_2$ divide this component by $(1+c\tau_2)^p$ with
$c^p\equiv C\bmod p$ in $J$. Terms involving $p$ have grade at
least $pe+1$, so the resulting grade is $2e+1$. The wild generator
$\rho=[1+p]$ displaces $\tau_2$ by value $p$ since its formal
difference is primitive at level one. Thus $\rho-1$ raises grade $j$
by at least $e$, exactly $e$ if $p\nmid j$, by binomial expansion
with unramified digits. On the projected unit the divided operator
modulo $p$ is
$-e^2\sum_{j=0}^{p-1}j\rho^j$, a unit times
$(\rho-1)^{p-2}$ by differentiating the geometric sum.
Lifting in powers of $\rho-1$ changes representatives only by
$p$-th powers. The successive input grades $le+1$, $2\le l\le p-1$,
are prime to $p$, giving output grade $pe+1<p^2$ prime to $p$.
Such a unit is not a $p$-th power even after unramified extension.
A root of grade below $p$ gives grade divisible by $p$ and a root
of higher or equal grade gives at least $p^2$. This contradicts
unramifiedness, since an unramified class dies over some unramified
extension.

\emph{The inert integral basis.}
Now $q=p^2$, $W=\Z_p[i]$. Write $\varphi$ for $q$-Frobenius
on $J$, $l_0=[J:K_w]$, $G_n=(1+pW)/(1+p^nW)$.
The $\epsilon$ part of principal units of $L_n$ tensored with $W$
is free of $W$-rank $2l_0|G_n|$. Indeed roots of unity of $p$-power
order have tame exponent $p+1$, and rationally the logarithm and
normal basis theorem give the rank. This summand is saturated
in the projected multiplicative completion as valuations have
trivial character.

Choose a normal residue basis $c_l=c^{q^l}$ over $\F_q$,
$0\le l<l_0$. For $a=1,h$ lift each root of $1-c_l X^a$ in
a finite unramified extension to $r$ with $[\pi](r)=\varphi r$,
using the polynomial $[\pi]$ above. The map $\varphi^{-1}[\pi]$
contracts each residue disc. Put
\[
 B_{a,l,n}=\epsilon\prod_r(1-\tau_n/\varphi^{1-n}r).
\]
The product descends by permutation. It is norm compatible by
$\prod_{[\pi](X)=Y}(1-X/r)=([\pi](r)-Y)/r^q$ since projection
removes the constant.

At level one these give bases in grades $1,h$ respectively.
For the latter assertion set $b=1/r$ temporarily, and let $b_0$
be its Teichm\"uller lift of the residue. The relation
$\varphi b=b^q/(1-pb^e)$ gives
$b\equiv b_0(1+p(\varphi^{-1}b_0)^e)\bmod p^2$.
In the product the first-order correction relative to
$1-[c_l]X^h$ (brackets here denote Teichm\"uller lift) is
\[
 -p\sum_{b_0^h=[c_l]}(\varphi^{-1}b_0)^e
       \frac{b_0X}{1-b_0X}.
\]
Its coefficients through degree $p$ vanish since
$e+qk\equiv-p-(p-1)k\not\equiv0\bmod h$ for $1\le k\le p$.
Higher corrections have grade $>h$. Projection selects the two
residue embeddings in grades $1$ and $h\equiv p\bmod e$, respectively.
Thus the leading digits $-c_l$ are bases in the selected embeddings.
Neither grade can be a leading grade of a $p$-th power by the
filtration calculation. Together these units are independent
modulo $p$ and have full rank at level one.

All wild translates of the $B_{a,l,n}$ form a basis at level $n$.
Indeed a nonzero relation module modulo $p$ would have nonzero
$G_n$-invariants by nilpotence of the augmentation ideal. Such
invariants are sums of translates, giving the independent restricted
norms by the injectivity proved above. Rank and reduction conclude.
In particular the restricted point classes modulo $p$ use only
the sums of translates of type $h$, by the grade calculation.

\emph{The inert contradiction.}
Take tame generators $\varphi^{1-n}B$ at level $n$, compatible
since $\varphi$ acts by $[-p]$ on tame torsion. Then the projected
units $R_n$ at $\tau_n$ are norm compatible by the fibre identity.
Write their expansion in the preceding basis with coefficients
$A_{a,l}\in W[[1+pW]]$, and evaluate $A_{a,l}(m)$ at $[v]\mapsto v^m$.
For $m\equiv1\bmod e$ the sum of weight $c^{-m}$ acts by
$e\sum_{v\in G_n}v^{-m}[v]$ on $R_n$. Its coefficient on the
$v$-translate of $B_{a,l,n}$ is $ev^{-m}A_{a,l}(m)$ modulo $p^n$.

Since $s>0$, $H_n$ vanishes modulo $p$, so
$A_{a,l}(1)\equiv0\bmod p$. In fact $A_{1,l}(1)\equiv0\bmod p^2$.
Indeed $H_n$ divided by $p$ and reduced modulo $p$ is a restricted
point by the full comparison, since $p\mid m_\delta$ and $n\ge2$.
Division here is unambiguous in the free projected lattice.
Only the type $h$ sums can occur. The weights of $Z_t$ modulo $p$
equal the difference of the weights at $q$ and $1$ divided by $p$.
As $v\equiv1\bmod p$ and both evaluations vanish modulo $p$,
the coefficient on each translate is
$e(A_{a,l}(q)-A_{a,l}(1))/p\bmod p$.
The local point condition on $Z_t$ now forces
$A_{1,l}(q)\equiv0\bmod p^2$ for every $l$.

The expansion also holds on formal germs, replacing $\tau_1$ by
$X$ at level one. The completed group ring acts by substitution
on finite jets modulo powers of $p$, which are finite $p$-groups
of principal series. Evaluation at $\tau_n$ after $\varphi^{1-n}$
on base coefficients, fixing external coefficients, gives level $n$.
These evaluations jointly detect equality. In each integral component
of a nonidentity quotient minus one the first term of minimal
coefficient valuation dominates uniquely as $v_p(\tau_n)\to0$.
Twisting does not change coefficient valuations.

In the differential embedding use the integral functional
\[
 C(V)=q[z^q]\log V(X(z))
 =q[X^q]\log V(X)-\frac{q}{p^q-p}[X]\log V(X).
\]
Indeed $z=X+X^q/(p^q-p)+O(X^{q+1})$ by comparing $[\pi]$,
and logarithmic differentiation gives integrality. Substitution
by $v$ multiplies $C$ by $v^q$ and $\epsilon$ preserves it.
The type $h$ generators have $C\equiv0\bmod p$ since before
projection they reduce to $1-c_l X^h$ and $h>q$. Consequently
\[
 qW_q(\chi)=C(R)=
 \sum_{a,l}A_{a,l}(q)C(B_{a,l,1})\equiv0\pmod{p^2},
\]
where the last argument denotes the corresponding germ.

Finally, in an integral $\Z_p$-basis of the external $W$ each
component $V$ of $R$ starts at $1+O(X^p)$. Its logarithm has
only degrees $1,p\bmod e$ by the two Teichm\"uller embeddings,
and its linear term vanishes. Hence
\[
 p[X^q]\log V\equiv([X^p]\log V)^p\pmod p
\]
with both sides integral, by expanding the logarithm through $q$.
The degree-$p$ coefficient uses the conjugate coefficient embedding
and equals $W_p(\chi^p)$ after applying it, since $z=X+O(X^q)$.
The degree-$q$ coefficient uses the differential embedding and
equals $W_q(\chi)$ since the linear term is zero. Absolute unramified
Frobenius $\sigma$ exchanges the two embeddings of $W$. Therefore
$pW_q(\chi)\equiv\sigma W_p(\chi^p)\bmod p$, and $W_p(\chi^p)$
is integral independently of $s$. Under $s>0$ the displayed
congruence for $C(R)$ forces this residue to vanish, as required.
\end{proof}

\subsection{The paired certificate and its two exceptions}
In the following computation $i,Z$ are abstract roots in
$\Q(i,\zeta_3)$, evaluated at each label. Put
\[
 S(r,j)=\tfrac14\sum_{\beta\in(\OO/f)^\times}
 \chi(\beta)^{-r}(yx^j)([\beta]B),\qquad
 \partial^{p-2}x=y\sum_j C_j x^j.
\]
Use $c=0$ at split primes and $c=1$ at inert primes. Compute
\[
 T_p=S(-p,c)\sum_j C_jS(p,j)
      =-p!\,S(-p,c)W_p(\chi^p).
\]
Here $\partial x=2y$, $\partial y=3x^2-1$. The indices satisfy
$r+1+2j\equiv0\bmod4$, so each sum counts one term per unit orbit.
Changing $B$ multiplies the factors by inverse roots of unity.
The product thus belongs to $\Q(i,\zeta_3)$. The coordinates are
integral. Indeed a point with nonintegral $x$ belongs to the formal
kernel and has prime-power order, excluding order 122. For order
61 at a place above 61 one Gaussian factor acts invertibly on the
formal kernel, forcing the other to kill the point, contrary to
primitivity. The integral basis $1,i,Z,iZ$ follows from the coprime
quadratic discriminants.

\begin{theorem}\label{paired}
For either twist and $p>150$, evaluate $T_p/p$ modulo $p$ at the four
labels. If each pair $(I,Z),(-I,Z^{-1})$ has at least one nonzero
residue, then $\Sh(E/M)[p^\infty]=0$.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:divided} gives integrality at every label.
A nonzero residue forces the corresponding divided value to be a
unit since the clearing factor is integral and $(p-1)!$ is a unit.
The permutation of cubic labels at split primes respects duality.
The lemma kills one component and equality of lengths kills the
other. The invariant part is already zero.
\end{proof}

\paragraph{Exact reconstruction.}
Every complex embedding satisfies $|x|<2^{14}$ and $|y|<2^{22}$.
The real period of $dx/(2y)$ on the identity component is
$2\int_0^1(1-u^4)^{-1/2}\,du>2$. Conjugation and rotation by $i$
then show that every nonzero period has modulus greater than one.
Any lift of a nonzero $f$-division point has modulus greater than
$1/122$. If $|x|\ge2^{14}$, the branch $x=u^{-2}$ with suitable
sign of $u$ gives a radial lift of modulus at most
$(1-2^{-28})^{-1/2}/128<33/4096<1/122$, a contradiction.
The equation gives the bound on $y$. With at most 1800 terms per
sum the conjugates of $S(-p,c)S(p,j)$ are bounded by
$2^{66+14(j+c)}$. Interpolating first at the two cube roots and
then at $\pm i$ costs a factor less than two, so each integral
coordinate is bounded by $2^{67+14(j+c)}$.

Both programs certify auxiliary torsion generators and reconstruct
signed integers by Chinese remaindering with modulus greater than
twice the corresponding bound. For the opposite embedding of $i$
on the same auxiliary points we conjugate the Gaussian labels,
exchanging $d(u_1),d(u_2)$ as well as negating $I$. One computes the moments by parity
as a rational series with denominator
$\prod_P(1-x(P)^2v)$ over primitive orbits. This follows by summing
geometric series. The denominator is integral by Galois stability,
of degree $D_0=900$ or $1800$ with coefficients below $2^{29D_0}$.
The first $D_0$ terms recover the numerator of degree $<D_0$.
The program uses series inversion and Lagrange inversion for the
derivative coefficients. Explicitly put
$J(v)=\sum_{k\ge0}\binom{2k}{k}v^k/(4^k(4k+1))$.
With $x=u^{-2}$ we have $z=uJ(u^4)$ for the local logarithm.
Writing $H=1/x(z)$, the chord formula gives the odd part in $z$
of $x(P+z)$ as $y(P)H'(z)/(1-x(P)H(z))^2$. Expanding and
inverting $z=uJ(u^4)$ yields
\[
 C_j=2(j+1)(p-2)![u^{p-3-2j}]J(u^4)^{1-p}.
\]
Only $j\le(p-3)/2$ of the parity of $(p-3)/2$ occur.
For comparison with the first program let $j_0$ be that parity
in $\{0,1\}$, $n=(p-3-2j_0)/4$, and
$C(v)=S(-p,c)\sum_{k\ge0} S(p,j_0+2k)v^k$.
Summing the coefficient formula gives
$(p-2)![v^n]J^{1-p}(2j_0+2+4v\,d/dv)C$.
Moving the derivative to $J^{1-p}$ and using
$J+4vJ'=(1-v)^{-1/2}$ gives the implemented expression
\[
 T_p=(p-1)![v^n](1-v)^{-1/2}C(v)J(v)^{-p}.
\]
All denominators through degree $n$ are units at $p$.
The other program computes the moments directly
with different auxiliary primes and iterates invariant differentiation.
They agree on the four coordinates modulo $p^2$, which are divisible
by $p$ before reduction of the quotient.

\par\medskip\noindent\textbf{Coverage.}\enspace
For each of 2227 primes from 151 through 20,000 we tested four
labels on each twist. Of 17,816 residues only the following two
vanish. The final column gives the residue at the dual label.
\begin{center}
\begin{tabular}{@{}rccc@{}}
\toprule
$p$ & Twist & Vanishing $(I,Z)$ & Dual residue\\
\midrule
349 & $E'_-$ & $(213,122)$ & 63\\
1237 & $E'_+$ & $(546,936)$ & 1064\\
\bottomrule
\end{tabular}
\end{center}
At 349 replacing $c=0$ by $c=2$ makes every residue nonzero.
Thus the original clearing factor vanished modulo 349.
At 1237 the low product $S(-p,0)S(p,1)$ is a unit at every
label, so the divided value itself is a nonunit. Requiring every
individual value to be a unit would miss this case. No pair fails.
Theorem~\ref{paired} and the small-prime certificates complete
the proof of Theorem~\ref{main} without GRH.

\section{Ranks without point search}\label{nosearch}

\subsection{The finiteness input}
We separate the following input from the unconditional computations.
Write (F) for finiteness of $\Sh(E/M)$ for the curve and field in
question. Accepting the OpenAI preprint of 19 December 2026
\cite{ShaAV} supplies (F) for every abelian variety over a number
field. Sutherland reports that all eight checks of the corresponding
Lean export passed \cite{Suth}. We use this result conditionally
throughout. For our two twists, Section~\ref{range} then leaves only
primes above $20\,000$ to settle the exact orders.

For clarity, the comparison statement restricts cocycles using
global geometric points. Triviality there implies triviality with
coefficients in local geometric points. Conversely a torsor with
a local point has one algebraic over the ground field in that
completion. Indeed choose an \'etale chart defined over the ground
field near the smooth local point, using independent coordinate
differentials. Its local image contains an open set. A ground-field
tuple in that set has a zero-dimensional fibre and a local lift,
necessarily algebraic. This gives triviality already with the
smaller coefficients, also at archimedean places.

\subsection{A conditional family criterion}
Here only, let $K$ be any imaginary quadratic field other than
$\Q(\sqrt{-3})$, $\mathrm{End}_K E=\OO_K$, and $M/K$ cyclic cubic
with generator $\sigma$. Write $\lambda$ for a nontrivial cubic
character of this extension, $b$ for a CM character of $E$ and
$L(b\lambda,s)$ for the primitive series. Set
\[
 e_0=(1+\sigma+\sigma^2)/3,\qquad
 r=\dim_{K(\zeta_3)}(1-e_0)(E(M)\otimes_{\Z}\Q).
\]
Since the nontrivial factor of $K[\Gal(M/K)]$ is the field
$K(\zeta_3)$, each of the four trace-zero labels has geometric
point multiplicity $r$. This argument concerns points only.

Choose a good rational prime $p>3$ unramified in $M/\Q$ and a
tame ideal $\mathfrak f$ prime to $p$ containing in its modulus
all bad places, ramification of $M/K$ and both character conductors.
Require that units inject modulo $\mathfrak f$,
$p\nmid h_K\#(\OO_K/\mathfrak f)^\times$ and $E(M)[p]=0$.
Include all places above $p\mathfrak f$ and infinity in $S$, with
no others. Take a finite unramified splitting field $D_p/\Q_p$
for the character values and prime-to-$p$ ray torsion, with
integers $W$. Write $\eta$ for a CM Tate line times a nontrivial
cubic character, $\delta=\omega_{\rm cyc}/\eta$ and
$V_\delta=D_p(\delta)$. Use the elliptic-unit determinant class
$z_\delta$ of Section~\ref{range} for this modulus, before any
division by a point. Choose an auxiliary smoothing ideal $\mathfrak a$
prime to $6p\mathfrak f$ with
$\Nm\mathfrak a-\eta(\sigma_\mathfrak a)$ a unit. Such a choice
exists by Chebotarev since the residual dual character is nontrivial.

\begin{theorem}[Conditional consequence]\label{fam}
Assume (F) and $L(b\lambda,1)=0$. Then $r\ge1$ and for any
admissible label and prime
\[
 \dim_{D_p} H^1_S(K,V_\delta)=r,\qquad
 \dim_{D_p} H^2_S(K,V_\delta)=r-1,\qquad
 r=1\ \Longleftrightarrow\ z_\delta\ne0 .
\]
Here $H^i_S$ denotes ordinary cohomology unramified outside $S$,
and nonvanishing is in characteristic zero.
\end{theorem}

\begin{proof}
The inducing character and its conjugate under field conjugation
have different infinity types. Its primitive theta series is
therefore a cuspidal weight-two CM newform. By the contrapositive
of Burungale--Tian \cite[Thm.~3.1]{BT} its central zero gives a
nonzero Bloch--Kato Selmer space. In Tate module conventions the
dual twist of the induced line is induced from
$\omega_{\rm cyc}/(b_p\lambda_p)$, again a nontrivial cubic label.
Shapiro identifies the finite conditions by the local projection
formula with crystalline coefficients at $p$ and by unramified
conditions elsewhere. Restricting to $M$ and taking the inverse
cubic eigenspace identifies the resulting line of coefficients
inside the Selmer problem for $E/M$. Kummer and (F) now give
$r\ge1$. This proves existence without coordinates.

The combined local finite space at $p$ for each label has dimension
one by formal logarithms, the normal basis theorem and the CM
differential. In particular the global finite space for $\eta$ maps onto the local finite line for $\eta$, opposite to $\delta$.
Indeed take any nontorsion trace-zero point $Q$. The points
$Q,\sigma Q$ are independent over $K$ modulo torsion by irreducibility
of $X^2+X+1$. In the matching embedding their logarithms, after a
common multiple into the exponential domain, are independent over
$\OO_K$ by exponentiation and hence over the algebraic numbers by
\cite[Thm.~2.2]{FP}. Projection at a cubic root $\nu\ne1$ gives
\[
 ((1-\nu^{-2})\log Q+(\nu^{-1}-\nu^{-2})\log\sigma Q)/3\ne0 .
\]
At finite places both rational invariant spaces vanish by finiteness
of local $p$-power torsion after restriction to $M$. Away from $p$
local duality and the Euler characteristic give zero rational first
cohomology. Global reciprocity against the opposite point and local
Tate duality now put every global first class in the finite space.
Kummer with (F) gives dimension $r$. The global Euler characteristic
is $-1$ and $H^0=0$, giving the second dimension.

For the last equivalence, apply the characterwise main conjecture
\cite[Thm.~5.2 and Cor.~5.3]{JLK} in the determinant formulation
\cite[(39) and Thm.~4.1]{BF} as in Section~\ref{range}.
Keep all Euler factors removed at the chosen modulus. On the tame
branch the algebra is a two-variable power series ring over $W$.
The inverse tautological action twisted by the cyclotomic character
specializes at $\eta$ to $\delta$. Residual invariants vanish by
$E(M)[p]=0$. Derived base change, cohomological dimension two and
the Euler characteristic thus give a minimal free complex in
degrees one and two of sizes $n+1,n$. The differential has generic
full row rank. By expansion in maximal minors a determinant generator
maps to the vector of signed maximal minors times a unit. The identity
over the fraction field holds in the free source and specializes
even at a rank drop. This vector survives exactly when the specialized
cokernel over $D_p$ is zero, equivalently $r=1$.
\end{proof}

\subsection{A finite witness}
Let $m=p^j$, $j\ge1$, and $H_j$ be the ray field of modulus
$\mathfrak f p^j$ with group $G_j$ over $K$. This field trivializes
both characters modulo $m$ and $\mu_m$ by the principal generator
formula and the norm. Take the smoothed inverse theta unit $U_j$
of \cite[Def.~3.2 and Prop.~3.3]{JLK}. At a degree-one prime of
norm $q$ splitting completely in $H_j$, outside the bad places and
the support of the unit, choose one reduction place. Test whether
\[
 \sum_{\tau\in G_j}\eta(\tau)^{-1}
 [(\tau U_j\bmod q)^{(q-1)/m}]\ne0
 \quad\text{in }\mu_m(\F_q)\otimes_{\Z/m}W/mW .
\]
Brackets are additive and $\eta(\tau)$ is reduced modulo $m$. Restriction after corestriction of the
twisted Kummer class gives the weighted sum up to the smoothing
unit. There is no division by the wild group order. Frobenius
evaluation gives the displayed power residue.

Conversely, an integral nonzero class survives modulo some $m$ by
finite generation, torsion-freeness from residual invariants and
the coefficient sequence. Restriction is injective since a central
element of $G_j$ acts on $W(\delta)/m$ by a scalar differing from
one by a unit, killing group cohomology. The restricted class is
a nonzero homomorphism on a finite quotient. Chebotarev in its
normal closure supplies a degree-one prime over the identity of
$G_j$ detecting it. Thus some finite test passes exactly when
$z_\delta\ne0$. No bound on the search follows.

\subsection{The two twists}
Return to $K=\Q(i)$. Take $p=7,151$ separately. Both are inert,
unramified in $M$, and prime to the tame ray degrees for $f=61,122$.
Units inject modulo 61. The unit curve has trace zero by pairing
$x$ and $-x$, hence supersingular reduction, as do its geometric
twists. There is no geometric $p$-torsion in reduction and the
formal logarithm is injective on the maximal ideal over the
unramified completions. Thus $E(M)[p]=0$ without a point search.
For $g=2+i$ the norm to $\F_p$ of $\eta((g))$ reduced in $\F_{p^2}$ is 5 times a cube
root of unity since $4\mid p+1$. It differs from 25 since
$5^3\not\equiv1\bmod p$.

At $j=1$ use the torsion sum of Section~\ref{range} with
$F_g=X^2-i/g$ on $Y^2=X^3-X$. The calculation uses the ray
translates themselves, before projecting onto any known point.
The first computation takes products in two coordinates, the
second finite-field logarithms at another prime. The counts
refer to the two twists times two cubic exponents at one CM
embedding. Coefficient Frobenius supplies the other embedding
since $p\equiv1\bmod3$.
\begin{center}
\begin{tabular}{rrrr}
\toprule
$p$ & Product prime & Logarithm prime & Passes per method\\
\midrule
7 & 72931601 & 1460341 & 4/4\\
151 & 266066145857 & 2118348101173 & 4/4\\
\bottomrule
\end{tabular}
\end{center}
Each column alone suffices. With (F), the zeros of Section~2 and
Theorem~\ref{fam} give trace-zero rank four on each twist.
Base rank zero follows independently from the nonzero base values
and \cite[Thm.~1.1]{BF}. The explicit bases proved earlier remain
unconditional.

\subsection{What a simple zero would have to imply}
Under the hypotheses of Theorem~\ref{fam}, fix one label with
$L'(b\lambda,1)\ne0$. Let $N$ be the corresponding CM and cubic
summand of $h^1(\mathrm{Res}_{M/K}E)(1)$ with coefficients in
$K(\zeta_3)$, specified by $L(\iota N,s)=L(b\lambda,s+1)$.
For its $p$-adic realization $V$, the Bloch--Kato order conjecture
in the formulation of \cite[\S0]{Nek} predicts
\[
 \operatorname{ord}_{0}L(\iota N,s)=
 \dim_{D_p}H^1_f(K,V^*(1))-\dim_{D_p}H^0(K,V^*(1)).
\]
By the Weil pairing the dual twist is another trace-zero line.
The right side equals $r$ by (F) and finite torsion. The left
side is one. Thus on the simple-zero locus the assertion
$z_\delta\ne0$ is equivalent to this particular order prediction.
This reduction assumes central vanishing throughout. It neither
proves the prediction nor equates the analytic orders of different
dual pairs.

\subsection{The complex derivative in the Gaussian examples}
The Green function calculation below is a differentiation of the
classical Eisenstein--Kronecker family. For the theta norm in the
second limit formula see \cite[Thm.~1.1(ii)]{BFK}. We did not
locate this precise smoothed normalization in the literature.
We make no priority claim. The variable differentiated here is
complex, unlike the $p$-adic setting of \cite[Thm.~1]{BDP}.

Use Section~2 with $f$ denoting its conductor $F$ and $F$ below
denoting a function. Write \(O=\mathbf Z[i]\), \(f=61,122\) according to block, \(\rho((a))=\bar a\,\xi(a)\), \(\xi(i)=i\). Use \(L_f\) with all factors at \(f\) removed, primitive for these labels. On the area-one torus \(\mathbf C/O\) put
\[
 H(z,u)=\sum_{w\in O}|z+w|^{-2u},\quad
 G=H_u(\cdot,0),\quad B=H_{uu}(\cdot,0),\quad
 \partial=(\partial_x-i\partial_y)/2.
\]
Write \(F_A(y)=\sum_{a\in(O/f)^\times}\xi(a)A(a/f+y)\), \(F=F_G\).
Counting four generators per ideal and differentiating in space gives, first for real part of $u$ greater than one,
\[
 L_f(\rho,1+u)=-\frac{f^{-1-2u}}{4u}\partial F_{H(\cdot,u)}(0).
\]
Indeed the spatial derivative contributes \(-u\bar z|z|^{-2-2u}\).

Take the Mellin transform of the periodic Gaussian \(\sum_w e^{-t|z+w|^2}\) using the measure \(t^{u-1}dt/\Gamma(u)\). Splitting at one and continuing the small-$t$ constant \(\pi/t\) gives the transform with \(\pi/t\) subtracted throughout for \(0<\Re u<1\). Poisson summation gives zero mean there and nonzero Fourier coefficients
\[
 \pi(\pi^2|m|^2)^{u-1}\Gamma(1-u)/\Gamma(u)
\]
in the positive-exponential basis. The split integral after removing the nearest term is smooth locally near the pole and analytic near zero in $u$ (the Mellin constant pole cancels against reciprocal gamma). Thus \(H(\cdot,0)=0\), with singular parts of $G$ and $B$ respectively \(-\log|z|^2\) and \(\log^2|z|^2\). Expanding the coefficients as distributions gives
\[
 \widehat G(m)=1/(\pi|m|^2),\qquad B=2(\mathcal L+2\gamma)G,
\]
for nonzero frequencies, with Euler constant \(\gamma\) and multiplier \(\mathcal L(m)=\log(\pi^2|m|^2)\), set to zero at zero. Consequently
\[
 L_f(1)=-\partial F(0)/(4f),\qquad
 L_f'(1)=-\partial F_B(0)/(8f)-2\log f\, L_f(1).
\]
At a central zero only \(-DF/(4f)\) survives, where \(DA=\partial(\mathcal LA)(0)\).

Put \(g=2+i\), \(V(z)=G(gz)-5G(z)\). In coordinates on the homothetic curve \(Y^2=X^3-X\) with $i$ acting by \((-X,iY)\), take \(U_g=X^2-i/g\). The duplication formula with \([2]P=[-i]P\) gives these four nonzero kernel roots (substitution gives \(Y(2P)=-iY(P)\)). Thus its divisor is \([g]^*(0)-5(0)\). Matching logarithmic singularities and cancelling constant Laplacians gives \(V=-\log|U_g|^2+\mathrm{constant}\). Set
\[
 R=F_V=-\sum_a\xi(a)\log|U_g(a/f+\cdot)|^2
       =\xi(g)^{-1} F(g\,\cdot)-5F .
\]
Pullback multiplies squared frequencies by 5. Hence
\[ DR=(g/\xi(g)-5)DF+(g/\xi(g))\log5\,\partial F(0). \]
The coefficient of $DF$ is nonzero since $|g|=\sqrt5$. At a central zero we obtain
\[
 \boxed{L_f'(\rho,1)=-DR/[4f(g/\xi(g)-5)].}
\]

\paragraph{Sampling at division points.}

Fix an inert auxiliary $p$ prime to \(30f\), for example 7. Let \(N=p^n,\ C_n=(O/N)^\times\). Define
\[
 K_\epsilon(y)=\sum_{m\ne0}\pi i(m_1-i m_2)
 \log(\pi^2|m|^2)e^{-4\pi^2\epsilon|m|^2}e^{-2\pi i m\cdot y}.
\]
Then
\[
 DR=\lim_{\epsilon\downarrow0}\lim_{n\to\infty}
 |C_n|^{-1}\sum_{c\in C_n}K_\epsilon(c/N)R(c/N).
\]
Indeed the integral of the product is the heat-regularized derivative. The function \(\mathcal LR\) is smooth near zero by the formula for $B$ and scaling, with at worst integrable log-squared singularities elsewhere. A cutoff near zero gives convergence there and the differentiated heat kernel decays exponentially off that neighborhood. For fixed $\epsilon$ all singularities of $R$ are nonzero points of denominator dividing \(5f\), so every $N$-grid point stays at distance at least \(1/(5fN)\). Counting grid points in dyadic annuli bounds the normalized absolute contribution within distance $h$ of the poles by
\(O_{f,\epsilon}(h^2(1+|\log h|)+N^{-2}\log N)\).
Thus full-grid averages \(A_N\) converge to the integral. The primitive average is \((p^2 A_N-A_{N/p})/(p^2-1)\). No interchange of limits is required.

The arguments of the logarithms are absolute squares of algebraic division values.

\paragraph{The weight obstruction.} With CRT origin \(1/f+1/N\), a generator \(\beta\) has residues $a$ and $c$. The opposite character on principal ideals is \(\beta/\xi(\beta)\), so the inverse weight modulo $N$ is \(\xi(a)c^{-1}\) in the chosen coefficient ring. In additive Kummer brackets the corresponding full sum after passage to division coordinates is
\[
 \tfrac14\sum_{a,c}\xi(a)c^{-1}[U_g(a/f+c/N)]\pmod{N}.
\]
Here \(1/4\) removes simultaneous associates, since $U_g$ is invariant under $i$ and the weights also descend. The usual ray norm and choice of torsion generator are understood as in the earlier test. Constant factors disappear by character summation.

Real logarithms of norms do not descend modulo $N$-th powers. The heat kernel samples many frequencies and is not the inverse character projector. Even knowing the distribution relation at all levels leaves a concrete ambiguity.

\paragraph{A modified distribution.} Define $Q$ as $R$ for the plus base character \(\xi_0\) before the cubic twist, retaining \(f=61\). The base calculation in Section~6 gives a nonzero central value. Deleting the extra Euler factor at the other prime above 61 preserves nonvanishing since its local parameter divided by 61 has absolute value \(1/\sqrt{61}\). Thus
\(\partial Q(0)=(g/\xi_0(g)-5)(-4f)L_f(\rho_0,1)\ne0\).
Set \(J(y)=Q(2y)-2Q(y)\). Scaling frequencies gives
\[
 \partial J(0)=0,\qquad DJ=2\log(4)\partial Q(0)\ne0 .
\]
Yet for each $a$ the inverse-weight sum for $J$ is zero at every level. In
\[
 \sum_c c^{-1}\big([U_g(a/f+2c/N)]-2[U_g(a/f+c/N)]\big)
\]
substitute \(d=2c\) in the first term. Its weight becomes \(2d^{-1}\) modulo $N$.

Moreover \(J(iy)=iJ(y)\) and
\(\sum_{pt=y}J(t)=\xi_0(p)^{-1}J(y)\).
Indeed $G$ has trace $G$ by its Fourier coefficients, $g$ permutes the $p$-kernel, and relabelling $a$ by $pa$ gives the factor. Doubling also permutes the $p$-kernel. At 11 even the distribution scalar matches the two cubic twists, since \(11^2=-1\bmod61\) makes the cubic character trivial there. The obstructing term is precisely the logarithm from differentiating the frequency scale. $J$ was deliberately formed by changing the wild argument. It does not represent a primitive simple Hecke zero. This rules out an inference using only those compatibilities and the two spectral tests. It gives no counterexample to the simple-zero implication.

\section{Remaining questions}
Accepting \cite{ShaAV} gives finite support without an effective bound on it. The exact orders 1 and 25 require excluding every prime above $20\,000$. The full BSD formula over $M$ also remains open. A sufficient uniform
input would be one unit divided value in every dual pair at every
larger prime. Alternatively one could prove $v_p(m_\delta)=i_\eta$
outside an effective finite set and handle the exceptions separately.
A failed pair of tests alone would not prove nonzero $\Sh$.
For the family, deriving a finite witness from a simple central zero remains the componentwise order problem of Section~\ref{nosearch}. The numerical leading coefficients over $M$
do not establish the exact analytic identity.

\paragraph{Reproducibility.}
For Section~\ref{nosearch}, run \texttt{python verify7.py} and \texttt{python verify151.py} separately. Each file includes both computations, checks the exact outputs and reads no point or data files. These are first-layer Robert sums at both primes, independent of the divided tests in Section~\ref{range}.

Use Python 3 and python-flint 0.9.0 with assertions enabled. The five original checks are \texttt{zeros.py}, \texttt{height.py}, \texttt{saturation.py}, \texttt{base.py} and \texttt{classes.py}. For the second twist run each of the six scripts with prefix \texttt{minus-} separately. They check the point, local descent data, height bounds, saturation, base value and cohomology inputs at 3, and the class and eigenspace bounds at 5. Keep \texttt{units.json} and \texttt{minus-units.json} alongside the scripts. The numerical comparisons over $M$ are separate from these certificates.

For a chosen interval run, for example, \texttt{python verify.py 149 151}
with Python 3.12 or later and assertions enabled. The index
\texttt{primes.csv} lists the passing labels for both twists at
each of the 2259 primes. Its small-prime entries encode $(I,j)$
as \texttt{I} followed by the root and \texttt{j} followed by the
exponent. The command checks this index against both detailed
tables and runs two methods on the chosen interval. For the full
arithmetic checks run the following in the directory containing the scripts.
\begin{verbatim}
python small.py 7 149
python large.py 151 20000 --method both
\end{verbatim}
The endpoints are inclusive and can be narrowed to any subinterval containing a prime. The second command
uses a C++17 compiler (\texttt{g++} with unsigned 128-bit integers)
and several GB of temporary space for the full range.
Option \texttt{--method table} checks the labels against the stored
coordinates only. In \texttt{small.csv}, $I=0$ denotes a formal
square root of $-1$ at inert primes and $j=1,2$ selects $Z^j$.
In \texttt{large.csv} the four coordinates of $T_p/p$ are on
$1,i,Z,iZ$. Each of the last two columns lists all passing labels
of one dual pair. Label $\mathrm L_{uv}$ uses
$((-1)^u I,Z^{1+v})$ for $u,v\in\{0,1\}$. Either initial choice
of roots works when all pass. We fix $(136,122)$ at 349 and
$(691,936)$ at 1237, so the exceptional label is $\mathrm L_{10}$
in both cases.

\clearpage
\paragraph{Acknowledgements.}
Under the author's direction, OpenAI Codex and Anthropic Claude Code contributed to the search for examples, proof development, implementation, literature review and preparation of the manuscript. Separate AI audits re-derived arguments and compared independent calculations, including the trace correction, the distinction between the two Selmer dimensions at 2, and the inherited classes on the second twist. These checks do not constitute human expert review. The author takes responsibility for the manuscript.

\end{document}